\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,left=25mm,right=25mm,top=27mm,bottom=27mm,includeheadfoot]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\DeclareMicrotypeSet[expansion]{bodytext}{encoding={T1,TS1},family={rm*,sf*}}
\UseMicrotypeSet[expansion]{bodytext}
\usepackage{xcolor,graphicx}
\definecolor{linkblue}{RGB}{17,74,120}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  pdftitle={Invariant tori at a folded saddle-node of periodic orbits}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\T}{\mathbb T}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\Id}{\operatorname{Id}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Imag}{\operatorname{Im}}
\newcommand{\mub}{\mu_{*}}
\newcommand{\mc}{\mathcal C}
\newcommand{\bhead}[1]{\par\noindent\textbf{#1.}\enspace}
\newcommand{\arc}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\title[Invariant tori at a fold of periodic orbits]{Invariant tori at a folded saddle-node of periodic orbits}
\author{Haibo Lu}
\thanks{Shanghai Institute of Technology, Shanghai, China. Email: \href{mailto:luhaibo1985@gmail.com}{luhaibo1985@gmail.com}.}
\date{}

\begin{document}
\begin{abstract}
When does a Hopf bifurcation of the averaged equations predict an
invariant two-torus in the original flow? We consider two fast and
two slow variables near a fold of fast periodic orbits. At a simple
type~II crossing, a zero of the slow drift crosses the fold.
The answer depends on the nonzero eigenvalue of the desingularized
slow flow, oriented to agree with slow time on the attracting sheet.
For all sufficiently small time scale ratios $\eps>0$, a positive
eigenvalue excludes invariant tori in a fixed neighbourhood for all
nearby parameters. For a negative eigenvalue we prove a nondegenerate
torus bifurcation under a generic condition on the integrated slow
drift. We compute the first-order parameter shift and prove that
throughout a one-sided interval of length $c\eps$ exactly one such
torus has its entire section in a prescribed shrinking neighbourhood.
\end{abstract}
\maketitle

\section{Introduction}

A fast oscillation with a slowly varying periodic envelope has two
natural phases. One records the position within a fast cycle, the
other the position within a cycle of the envelope. When do the two
phases parametrize an invariant torus? Vo \cite[\S3.5]{Vo} raised
this question near a fold of fast periodic orbits.

We study smooth autonomous equations in fast time
\begin{equation}\label{eq:system}
  \dot X=f(X,s,\mu,\eps),\qquad
  \dot s=\eps g(X,s,\mu,\eps),\qquad X,s\in\R^2 .
\end{equation}
The two fast variables $X$ describe the oscillation. During one
oscillation the two slow variables $s$ change by $O(\eps)$. We fix
$\eps>0$ small and vary the real parameter $\mu$.

\subsection*{What folds, and what crosses the fold?}
At $\eps=0$ each value of $s$ specifies a planar fast system.
In Figure~\ref{fig:fold}(a,b), for instance, $s=(y,z)$ and the fast
cycles are circles of radius $1+r$ with $y=-r^2$. Each point
$(r,y,z)$ of this surface represents a whole cycle. The projection
onto the slow plane folds along $y=0$. For fixed $z$ and small
$y<0$ the inner circle attracts and the outer circle repels. At
$y=0$ they coalesce in a cycle of finite period. For $y>0$ there
is no nearby cycle.

For a fast cycle $\Gamma$ of period $T$, write $e^x$ for its
transverse multiplier. Its logarithm $x$ is the integral of the fast
divergence over one period \eqref{eq:intrinsic}. Thus $x<0$ on the
attracting sheet, $x>0$ on the repelling sheet and $x=0$ at the fold.
The integrated slow drift on $\Gamma$ is
\[
  B=\int_0^T g(\Gamma(t),s,\mu,0)\,\dd t .
\]
Away from the fold the leading velocity of $s$ in slow time
$\tau=\eps t$ is $B/T$ \cite{RVW}. In the example, let $B=(B_1,B_2)$.
Differentiating $y=-r^2$ along the slow flow gives
$-2r\,\dd r/\dd\tau=B_1/T$, so the equation for $r$ is singular at
the fold. We multiply the slow vector field by $-2rT$ to obtain
the regular equations $r'=B_1$, $z'=-2rB_2$. The factor is positive
for $r<0$. Thus the \emph{desingularized slow flow} agrees in
orientation with slow time on the attracting sheet.

The two equations for an equilibrium now have two kinds of solutions.
An \emph{ordinary} equilibrium satisfies $B=0$. At a \emph{folded}
singularity the drift is tangent to the projected fold, so here
$r=B_1=0$ suffices. In Figure~\ref{fig:fold}(c) the ordinary branch
meets the folded branch as it crosses the fold at $\mu=0$.
At a \emph{folded saddle-node of type~II} the two branches exchange
stability in a transcritical bifurcation on the centre manifold.
The centre direction is transverse to the fold \cite[\S3.5]{Vo}.

\begin{figure}[htbp]
\centering
\includegraphics{figures/cycle-fold.pdf}
\caption{Type~II in \eqref{eq:bad} at $\eps=0$ (schematic).
The disk and square mark the same two cycles in (a) and (b).}\label{fig:fold}
\end{figure}

\subsection*{Vo's conjecture}
After averaging over the fast phase, one retains a radial variable
measuring displacement across the cycle and the two slow variables.
Theodore Vo calls the type~II crossing in this setting a \emph{toral
FSN~II} \cite[\S3.5, pp.~13--14]{Vo}. He argued that a nearby Hopf
bifurcation of the averaged equations would give rise to a periodic
modulation of the amplitude. The bifurcation is singular in the sense
that its frequency in fast time tends to zero with $\eps$.

Does this modulation persist when the fast phase is restored?
In \emph{Generic Torus Canards}, Vo \cite[\S9.3, p.~45]{Vo}
reported numerical evidence and conjectured that
``a toral FSN II would persist in the fully perturbed
problem as a singular torus bifurcation, at an $O(\eps)$-distance from
the toral FSN II.''
Here we measure distance in the transverse parameter $\mu$ from the
singular value $0$.

In the original system \eqref{eq:system} with $\eps>0$, a periodic
orbit making one turn near the reference cycle meets a local
three-dimensional section at a fixed point $u_*$ of the first
return map $P$. Its three return multipliers are the eigenvalues of
$DP(u_*)$. At a nondegenerate Neimark--Sacker bifurcation \cite{KS}
a conjugate pair crosses the unit circle and a small invariant circle
$C$ bifurcates from $u_*$. Since $P$ maps $C$ onto itself and preserves
its orientation, the surface swept out by $C$ in one turn closes to a
torus (Figure~\ref{fig:lift}). This is the bifurcation we seek.

\begin{figure}[htbp]
\centering
\includegraphics{figures/circle-lift.pdf}
\caption{The torus swept out by $C$ (schematic). The dashed
curve is the periodic orbit through $u_*$.}\label{fig:lift}
\end{figure}

\subsection*{The two cases at a simple type~II crossing}
The desingularized slow flow has eigenvalues $0$ and $-a$ at the
crossing, in the normalization of \eqref{eq:desing}.
Vo's saddle-node classification \cite[Definition~3.3]{Vo} permits
either sign of $-a$. We assume a nondegenerate fold and a simple
transcritical exchange as in Definition~\ref{def:II}.

\emph{Real multipliers ($a<0$).}
For all nearby $\mu$ and sufficiently small $\eps>0$, the periodic
orbit has three real multipliers. It is the only nonempty compact
invariant set in a fixed tube (Theorem~\ref{thm:main}).
The example in Figure~\ref{fig:fold} has this sign. It satisfies
the transcritical condition as well as Vo's three integral conditions
$x=B_1=B_2=0$ \cite[\S3.5]{Vo}. Thus Proposition~\ref{prop:bad}
disproves the broad reading of the conjecture in which the type~II
geometry alone suffices. The example also illustrates a pitfall in
averaging. At the reference speed one finds a Hopf bifurcation in
\eqref{eq:falsemean}. Weighting each phase by the time spent there
on neighbouring cycles reverses the sign of the radial derivative
of the first slow drift \eqref{eq:correct}.

\emph{The oscillatory case ($a>0$).}
What if the folded node on one side of the exchange is attracting?
Both of its eigenvalues are then negative, so the counterexample does
not apply. For every sufficiently small $\eps>0$,
Theorem~\ref{thm:main} gives a unique nearby crossing of the unit
circle by a conjugate pair at
\[
   \mu=\mub(\eps)=\mu_1\eps+O(\eps^2).
\]
The first-order shift $\mu_1$ in \eqref{eq:shift} can vanish.
A different coefficient determines our test for nondegeneracy.
Let $L$ be the limit of the cubic coefficient in the radial change
per return. To compute $L$ from \eqref{eq:L} we need only first
and second derivatives of the integrated drift on the surface of
fast cycles.

If $L\ne0$, the original periodic orbit undergoes a nondegenerate
torus bifurcation. This condition is open and dense among simple
oscillatory crossings. Let $\rho=\dd x/\dd\mu$ along the ordinary
branch at $\mu=0$. There is a constant $c>0$, independent of $\eps$,
such that for every sufficiently small $\eps>0$ the flow has an
invariant $C^2$ two-torus throughout the interval
\[
  0<|\mu-\mub(\eps)|<c\eps,\qquad
  \rho L(\mu-\mub(\eps))<0 .
\]
For the local count we consider embedded invariant $C^1$ two-tori
in a small tube whose entire section lies in the box \eqref{eq:countbox}.
Its widths are proportional to $\sqrt\eps$ in the fast direction and
to $\eps$ in the slow directions. For $|\mu-\mub|<c\eps$ the count is
one on the indicated side and zero at the crossing and on the other side.
Figure~\ref{fig:shift} illustrates the case $\mu_1<0$, $\rho L>0$
of Section~\ref{sec:example}, with $c$ small enough that
$\mub+c\eps<0$.

\begin{figure}[htbp]
\centering
\includegraphics{figures/parameter-shift.pdf}
\caption{Shift and local torus count in \eqref{eq:model} at fixed
small $\eps>0$ (schematic). The estimate ends at the open circles.}\label{fig:shift}
\end{figure}

\subsection*{What the averaged Hopf bifurcation predicts}
To compare an averaged flow with the return, we measure time in
turns and use the same slow coordinates. We require agreement on
the fast cycles at $\eps=0$ as in \eqref{eq:compat}. There the
averaged radial field vanishes, its radial derivative at fixed slow
variables is $x$, and the slow drift per turn is $B$.
At each spectral crossing we normalize the complex amplitude $w$ by
$x-x_*=w+\bar w+O(|w|^2)$, where $x_*$ denotes the radial coordinate
of the equilibrium or return fixed point.

For $a>0$ and $L\ne0$ the real Hopf cubic then tends to $L$
(Corollary~\ref{cor:average}). Thus the averaged limit cycles and
the original tori bifurcate on the same side of their respective
critical parameters. The first-order shifts can differ, as in
Section~\ref{sec:example}.

When $L=0$, even an average satisfying these conditions can mislead.
For every fixed $\eps>0$ the averaged system \eqref{eq:shadow} has
a nondegenerate Hopf bifurcation. The original system \eqref{eq:center}
has a centre with tori at $\mu=0$ and no nearby torus for $\mu\ne0$.
For general $a>0$, Proposition~\ref{prop:higher} gives a test based on
the cubic of the exact return at $\mu=\mub(\eps)$ along the branch of
one-turn periodic orbits. In the analytic case, this bifurcation is
nondegenerate for all sufficiently small $\eps>0$ if and only if the
expansion of the cubic has a first nonzero term.

\subsection*{Earlier results and the role of the third multiplier}
Singular Hopf bifurcations at folds of fast equilibria already involve
a weak third direction \cite{G,GM,Kris}. For one fast and two slow
variables, Guckenheimer \cite[\S3.1]{G} computed two contributions
to the real cubic of a normal form. Under analyticity assumptions,
Kristiansen \cite[Theorem~1.3]{Kris} connects periodic orbits to
strong canard cycles. At a fold of fast cycles we must also account
for the fast phase.

For type~II, Vo \cite[Theorem~8.3]{Vo} states an error bound for
$t=O(\eps^{-1/2})$. Invariance under repeated returns requires a
separate proof. The averaging theorem of Rink, Vo and Wechselberger
\cite[Assumption~2.5 and p.~24]{RVW} requires normal hyperbolicity,
which fails at the fold. Jelbart, Kuehn and Kuntz \cite{JKK} study
passage through a regular fold of cycles on three time scales.

Burke et al.\ \cite[Appendix~A]{Burke} analyse a torus bifurcation
of the forced van der Pol equation by second-order averaging.
C\^andido and Novaes \cite{CN} treat periodically perturbed planar
systems. The quadratic jerk example of C\^andido
\cite[Theorem~4.1]{Candido} starts from a zero--Hopf equilibrium
and also has a planar section.

On our three-dimensional section the angle of the conjugate pair
at the crossing is of order $\sqrt\eps$, while the third multiplier
differs from one by order $\eps$. Hence the leading displacement
after rescaling has a zero eigenvalue alongside the imaginary pair.
Theorems B and C of Pereira \cite[\S2.3]{Pereira} for near-identity
maps require nonzero real parts for all eigenvalues outside the pair.

We rescale the exact return and average over the closed orbits of
a planar centre. The response of the third coordinate to a change
in amplitude contributes to $L$. Omitting it in Section~\ref{sec:example}
would give $+1/4$ instead of $-1/4$. The local Neimark--Sacker theorem
\cite{KS} applies at fixed $\eps$. For an interval of length $c\eps$
we need uniform estimates as the invariant circle shrinks to a point.

\bhead{Organization}
Sections~\ref{sec:data} and \ref{sec:counter} give the criterion
and the counterexample. We prove Theorem~\ref{thm:main} in
Sections~\ref{sec:spectrum}--\ref{sec:count}, proceeding from the
multipliers to the cubic, invariant circles and the local count.
Section~\ref{sec:cancel} treats cancellation of two nonzero terms in
$L$. Section~\ref{sec:transfer} compares averaged flows with the
return and gives higher-order tests when $L=0$.
Sections~\ref{sec:example} and \ref{sec:ph} apply the criterion to a
polynomial oscillator and to the Politi--H\"ofer model \cite[\S4]{Vo}.
Appendices~\ref{sec:feedback-proof} and \ref{sec:verify} give the
higher-order calculation and interval bounds, respectively.

\bhead{Conventions and notation}
Smooth means $C^\infty$ jointly in variables and parameters near the
reference cycle, with a smooth extension through $\eps=0$.
On shrinking a fixed neighbourhood, we may differentiate smooth
remainders in local expansions any fixed finite number of times.

Each return follows one positive turn of a cycle of minimal period.
We measure phase in turns on $\T=\R/\mathbb Z$ and arguments of
complex numbers in radians. Taylor coefficients of pure squares
include the factor $1/2$.

\section{A criterion on the fast cycles}\label{sec:data}

Most of the bifurcation test takes place at $\eps=0$ in
\eqref{eq:system}. We use the fast return to identify the fold.
On the resulting family of cycles, derivatives of the integrated
slow drift determine the sign of the nonzero eigenvalue and, in the
oscillatory case, the limiting cubic. To locate the bifurcation to
first order we also need variations of the full return.

\subsection{Coordinates and integrated drift}
Fix a reference fast cycle at $s=0$, $\mu=0$, of finite positive period
$T_0$. A local section in the fast plane, extended over the slow variables,
has a scalar coordinate $r$ with reference point $r=0$. Write the
layer return as $r\mapsto r+D(r,s,\mu)$, with $D_s$ the row of slow
partial derivatives of $D$. Assume
\begin{equation}\label{eq:fold}
 D=D_r=0,\qquad D_{rr}\ne0,\qquad D_s\ne0
 \quad\text{at }(0,0,0).
\end{equation}
The surface $\mc_\mu$ of cycles modulo phase is given by $D=0$.
To locate the fold we first solve $D_r=0$ for $r$, using $D_{rr}\ne0$.
Since $D_r=0$ there, the slow derivative of the resulting displacement
is just $D_s$. We can therefore solve $D=0$ for one slow coordinate.
The fold projects to a smooth curve in the slow plane.

For a cycle $\Gamma$ in this surface let $T$ be its period and set
\begin{equation}\label{eq:intrinsic}
 x=\log(1+D_r)=\int_0^T \tr D_X f(\Gamma(t),s,\mu,0)\,\dd t,
 \qquad
 B=\int_0^T g(\Gamma(t),s,\mu,0)\,\dd t .
\end{equation}
The fast variational flow has one tangent multiplier equal to one.
Its determinant over a period is therefore $1+D_r$, which gives
the formula for $x$. Both $x$ and $B$ are independent of the section
and the initial phase. We assume $B=0$ at the reference cycle.

We use $x$ to distinguish the two sheets, with $x<0$ on the attracting
sheet. Choose a defining function $y=y(s,\mu)$ for the projected fold
and a coordinate $z=z(s,\mu)$ along it, both zero at the reference
point. At the fold the tangent in the $r$ direction has zero slow
projection, but $\partial_r x=D_{rr}\ne0$. Thus $(x,z)$ are local
coordinates on $\mc_\mu$ and we may write
\begin{equation}\label{eq:surface}
 y=m(x,z,\mu),\qquad
 m(0,z,\mu)=m_x(0,z,\mu)=0,\qquad m_{xx}(0,0,0)=-1 .
\end{equation}
At fixed $z$ the projected curve has quadratic contact with $y=0$
by $D_{rr}\ne0$ and $D_s\ne0$. We have rescaled $y$ by a constant
to normalize $m_{xx}$.

Write $(U,V)^T=D_s(y,z)B$ as a function of $(x,z,\mu)$ on $\mc_\mu$.
We assume $U_x(0)\ne0$. To arrange that $V_x(0)=0$, we replace
$z$ by $z-V_x(0)y/U_x(0)$. Since $m_x(0)=m_z(0)=0$, this change
preserves \eqref{eq:surface} and the tangent vector along which
we differentiate with respect to $x$ at the reference point.
In these coordinates we write
\begin{equation}\label{eq:drifts}
 \begin{aligned}
 U&=-a x+e z+p\mu+\gamma x^2+
 O\bigl(|x|^3+|x|\,|(z,\mu)|+|(z,\mu)|^2\bigr),\\
 V&=\phantom{-a x+{}}\beta z+q\mu+\eta x^2+
 O\bigl(|x|^3+|x|\,|(z,\mu)|+|(z,\mu)|^2\bigr).
 \end{aligned}
\end{equation}
Here $U$ and $V$ are integrals over one turn. If we start with time
averages, we multiply each average by the period of the corresponding cycle.

\subsection{The type II condition}
On $\mc_\mu$ the slow equations in slow time are
$m_x \dot x=(U-m_z V)/T$, $\dot z=V/T$.
Multiplication by $Tm_x$ gives the regular equations
\begin{equation}\label{eq:desing}
 x'=U-m_z V,\qquad z'=m_x V .
\end{equation}
We have $Tm_x>0$ on the attracting sheet. With this orientation
the nonzero eigenvalue at the reference point is $-a$.

\begin{definition}\label{def:II}
A \emph{simple type II crossing} satisfies \eqref{eq:fold},
$B(0)=0$ and, in \eqref{eq:drifts},
\begin{equation}\label{eq:II}
 a e\beta\ne0,\qquad \rho=\frac{p-e q/\beta}{a}\ne0 .
\end{equation}
We call the sign $a>0$ oscillatory.
\end{definition}

On the folded branch $x=U=0$, so $z=-p\mu/e+O(\mu^2)$.
On the ordinary branch we solve $U=V=0$ to obtain
\begin{equation}\label{eq:ordinary}
 x=\rho\mu+O(\mu^2),\qquad z=-q\mu/\beta+O(\mu^2).
\end{equation}
For the extended system \eqref{eq:desing}, $\mu'=0$, the linear part
of the centre graph is $x=(e z+p\mu)/a$. On this graph
\begin{equation}\label{eq:TC}
 z'=-\frac{1}{a}(e z+p\mu)(\beta z+q\mu)+O(|(z,\mu)|^3).
\end{equation}
At fixed $\mu$ the centre direction is transverse to $x=0$ precisely
when $e\ne0$. For $a e\ne0$ the quadratic coefficient in
\eqref{eq:TC} is nonzero exactly when $\beta\ne0$. The slopes
$-p/e$ and $-q/\beta$ are then distinct exactly when $\rho\ne0$.
Thus \eqref{eq:II} gives an exchange of stability on the centre
graph. The three zero integrals in \eqref{eq:intrinsic} alone
do not imply this exchange.

In the oscillatory case the limiting cubic of the return will be
\begin{equation}\label{eq:L}
 \boxed{\displaystyle L=\frac{1}{2a}
 \left(\gamma-\frac{2e\eta}{\beta}\right).}
\end{equation}
In a second normalized slow chart, $\tilde y=k(y,z,\mu)y$ with
$k(0)=1$ by \eqref{eq:surface}. Since $a\ne0$, $\tilde V_x(0)=0$
implies $\tilde z_y(0)=0$. On $\mc_\mu$ at $z=\mu=0$, $y=O(x^2)$,
so $\tilde z(x,0,0)=O(x^4)$. Writing $l=\tilde z_z(0)\ne0$, we
obtain $\tilde e=e/l$, $\tilde\eta=l\eta$, with $a,\beta,\gamma$
unchanged. Thus $L$ is intrinsic, as is the derivative $\rho$ of
$x$ along the ordinary branch. Formula \eqref{eq:L} requires no
extension of the drifts off $\mc_\mu$.

\subsection{Bifurcation in the original equations}
Let $P_{\mu,\eps}$ be the first return on the three-dimensional
section. The weak multiplier $\lambda_3$ is characterized by smooth
extendibility of $(\lambda_3-1)/\eps$ in $(\mu,\eps)$ through the
origin.

Following \cite{KS}, we use $\Rea(\bar\lambda c_3)$ for the cubic
of $w\mapsto\lambda w+c_3 w|w|^2+O(|w|^4)$ in a complex centre
coordinate at criticality. In any smooth section chart $(x,y,z)$
extending $x$ in \eqref{eq:intrinsic}, we normalize the right
eigenvector to have first component one. The leading deviation in
$x$ is then $w+\bar w$.

\begin{theorem}\label{thm:main}
Suppose that \eqref{eq:system} has a simple type II crossing.
There is a smooth local branch $u_*(\mu,\eps)$ of section points,
unique among nearby fixed points for $\eps>0$, limiting to
\eqref{eq:ordinary} at $\eps=0$. Set
\begin{equation}\label{eq:S}
 S(\mu,\eps)=\log\det DP_{\mu,\eps}(u_*(\mu,\eps)).
\end{equation}
If $a<0$, the three multipliers are real. In a fixed tube about the
reference cycle, the periodic orbit through $u_*$ is the only
nonempty compact invariant set for all nearby $\mu$ and sufficiently
small $\eps>0$.

If $a>0$, the following conclusions hold for every sufficiently small
$\eps>0$. A simple conjugate pair crosses the unit circle at a unique
nearby parameter
\begin{equation}\label{eq:shift}
 \mub(\eps)=\frac{\beta-S_\eps(0,0)}{\rho}\eps+O(\eps^2).
\end{equation}
The periodic orbit there is $O(\eps)$ from the reference cycle, with
period $T_0+O(\eps)$. Writing the pair at the crossing as
$\lambda,\bar\lambda$, $\Imag\lambda>0$, and the third multiplier as
$\lambda_3$, we have
\begin{equation}\label{eq:spec}
 \arg\lambda=\sqrt{a\eps}+O(\eps^{3/2}),\qquad
 \lambda_3=1+\beta\eps+O(\eps^2),\qquad
 \partial_\mu\log |\lambda|=\rho/2+O(\eps).
\end{equation}
The first Lyapunov coefficient of the return satisfies
\begin{equation}\label{eq:asym-l}
 \ell(\eps)=L+O(\eps).
\end{equation}

If also $L\ne0$, this is a nondegenerate Neimark--Sacker bifurcation.
There are constants $c,\eps_0>0$ such that the original flow has a
bifurcating invariant $C^2$ two-torus whenever
\begin{equation}\label{eq:wedge}
 0<\eps<\eps_0,\qquad
 0<|\mu-\mub(\eps)|<c\eps,\qquad
 \rho L(\mu-\mub(\eps))<0 .
\end{equation}
Its section shrinks to $u_*$ as $\mu\to\mub(\eps)$ for fixed $\eps$.
The number of contracting normal directions is the number of negative
entries in $(L,\beta)$. The other normal directions expand.
For each such $\eps$, arbitrarily close to $\mub(\eps)$ on this
side there are parameter values with every orbit dense on the torus
and other values with a periodic orbit on it.

For $a>0$ and $L\ne0$ this description is locally exhaustive on the following
scale. Write $u_*=(x_*,y_*,z_*)$. Count embedded invariant $C^1$
two-tori in a fixed small flow tube whose entire section lies in
\begin{equation}\label{eq:countbox}
 |x-x_*|<r_0\sqrt\eps,\qquad
 |(y-y_*,z-z_*)|<r_0\eps .
\end{equation}
For some $r_0>0$, on decreasing $c,\eps_0$ if necessary, there is
exactly one such torus in \eqref{eq:wedge} and none for
$0<\eps<\eps_0$, $|\mu-\mub|<c\eps$, $\rho L(\mu-\mub)\ge0$.
\end{theorem}

The condition $L\ne0$ in \eqref{eq:L} is generic relative to the
singular data of Definition~\ref{def:II} with $a>0$. For density,
add $\kappa y$ to the $y$ component of the slow field inside the
factor $\eps$. The extra drift per turn is $\kappa Tm$ on the
cycle surface. Its first derivatives in \eqref{eq:drifts} vanish,
and its contribution to $\gamma$ is $-\kappa T_0/2$. Since $\eta$
is unchanged, we can obtain $L\ne0$ by an arbitrarily small smooth
perturbation on a tube. The same perturbation works locally in the
analytic category. Openness follows from smooth dependence of the
cycles in their surface coordinates.

The first-order shift $\mu_1$ in \eqref{eq:shift} depends on the
choice of transverse parameter. Replacing $\mu$ by $\mu+k\eps$
preserves the layer data and gives $\mu_*^{\rm new}=\mub-k\eps$.
In particular the shift is $O(\eps^2)$ for $k=\mu_1$. Once the
parameter is fixed, we can compute $S_\eps(0,0)$ from the variational
equations on the reference turn alone, as in \eqref{eq:Seps}.

\section{A type II crossing with no local torus}\label{sec:counter}

Even for a family of circles the sign in Definition~\ref{def:II}
matters. We use phase as the independent variable to exclude tori
directly in the full system. We then compare two ways of integrating
over phase, first at the reference speed and then at the speed of
each neighbouring cycle.

\subsection{A change of speed}
On a fast annulus use the coordinates
\[
 X=(1+r)(\cos 2\pi\phi,\sin 2\pi\phi),\qquad \phi\in\T .
\]
Let $y,z$ denote the physical slow variables, before the normalization
\eqref{eq:surface}. Put $C=\cos 2\pi\phi$, $W=1+r C$. Consider
\begin{equation}\label{eq:bad}
 \begin{aligned}
 \dot\phi&=W, & \dot r&=W(y+r^2),\\
 \dot y&=\eps W(r+z+y-4C), & \dot z&=\eps W(\mu-z).
 \end{aligned}
\end{equation}
These are analytic equations on an annulus, with $W>0$ for $|r|<1/3$.
We use the following hypotheses of Vo \cite[\S\S2.1, 2.3]{Vo}
locally near the reference circle. Assumption~2.1 requires a layer
family of cycles of finite positive period, parametrized by the slow
variables on each regular sheet. In Assumption~2.2 a nondegenerate
fold separates sheets with negative and positive transverse Floquet
exponents. The exponent vanishes on the fold and the averaged
quadratic radial coefficient $\bar b$ is nonzero there.
Assumption~2.3 requires the folded cycles to be disjoint from any
manifold of layer equilibria.

\begin{proposition}\label{prop:bad}
At $r=y=z=\mu=0$, \eqref{eq:bad} satisfies the fast-cycle hypotheses
of \cite[Assumptions~2.1--2.3]{Vo}, the three integral conditions of
\cite[\S3.5]{Vo}, and the type II transcritical geometry.
For every $\eps>0$ it has no compact invariant two-torus in $|r|<1/3$.
\end{proposition}

\begin{proof}
We verify the hypotheses on the family of circles and then show
that a compact invariant set contains at most one point at each phase.

\bhead{Step 1. Geometry}
For $\eps=0$, $\dd r/\dd\phi=y+r^2$. The circles $y=-r^2$
have period $T=\int_0^1W^{-1}\dd\phi$ in physical time,
with $3/4<T<3/2$ (Assumption~2.1).
Their log multiplier is $2r$. Thus the exponent $2r/T$ changes
sign from negative to positive across $r=0$. There $D_y=1$,
$D_{rr}=2$, and the physical radial field $W(y+r^2)$ has quadratic
coefficient one at every phase, so $\bar b=1$ (Assumption~2.2).
Since $W>0$, the entire annulus is free of layer equilibria
(Assumption~2.3).

On each circle the time element is $\dd\phi/W$. Integrating with
this weight gives the slow drifts $(r+z-r^2,\mu-z)$. Both vanish
at the reference circle, as does the log multiplier. These are the
three conditions in \cite[\S3.5]{Vo}. We multiply the slow field
by $-2rT$ and denote the desingularized time by $\sigma$. Then
\[
 \frac{\dd r}{\dd\sigma}=r+z-r^2,\qquad
 \frac{\dd z}{\dd\sigma}=-2r(\mu-z).
\]
The folded branch is $(r,z)=(0,0)$. On the ordinary branch
$z=\mu$ and $r=-\mu+O(\mu^2)$. The strong eigenvalue is $+1$
and the centre direction is $r=-z$. On the extended centre
manifold the second equation reduces to
$\dd z/\dd\sigma=2z(\mu-z)+O(|(z,\mu)|^3)$, giving the transcritical
exchange. With $x=2r$ and normal slow coordinate $2y$ in
\eqref{eq:surface}, we obtain $a=-1$, $e=2$, $\beta=-1$, $\rho=-2$.

\bhead{Step 2. Compact invariant sets}
Since $W>0$, we can divide \eqref{eq:bad} by $W$ and use a prime
for $\dd/\dd\phi$. Let $K$ be a compact invariant set in the tube.
On $K$ we must have $z=\mu$, since any other solution of
$z'=\eps(\mu-z)$ is unbounded in backward time. For two orbits in
$K$ at the same phase, set $v=y_1-y_2$ and $k=r_1+r_2$. Subtracting
the equations and differentiating once gives
\begin{equation}\label{eq:max}
 v'=\eps(r_1-r_2+v),\qquad
 v''=(k+\eps)v'+\eps(1-k)v .
\end{equation}
The pairs of points in $K$ at equal phase form a compact set,
invariant under simultaneous evolution in phase time. If the maximum
of $v$ on this set were positive, we would have $v'=0$ and $v''\le0$
at a maximizing pair. But $k<2/3$, so \eqref{eq:max} would give
$v''>0$. Thus $v\le0$. Interchanging the two points gives $v=0$
identically, whence $r_1=r_2$ by the first equation. Consequently
$K$ has at most one point at each phase. If $K$ is nonempty, the orbit of any of its
points returns after one turn and covers $K$.
\end{proof}

\subsection{Where a radial derivative can change sign}
We first evaluate the coefficients of \cite[\S2.3, (8.4)]{Vo} at
$r=y=z=\mu=0$. On the reference circle $\dot\phi=1$ and the period
is one, so $\bar u=\int_0^1u(\phi)\,\dd\phi$. At fixed phase $r$
is exactly the displacement along the outward unit normal. With
$s=(y,z)$ the normal component of the fast field is $F=W(y+r^2)$.
Since $F_r=0$ on this circle, the scalar normal variational solution
is $\Phi=1$ and Vo's radial coefficients reduce to
\[
 (a_1,a_2)=F_s=(1,0),\qquad b=\tfrac12 F_{rr}=1.
\]
Let $\alpha_j$ and $\beta_{\rm V}$ denote the primitives of
$a_j-\bar a_j$ and $b-\bar b$ vanishing at $\phi=0$
(Vo's $\alpha_j$ and $\beta$). They vanish identically. The mixed
coefficients in the radial equation are therefore
\[
 c_j=F_{rs_j}+2\alpha_j b-2\beta_{\rm V}\bar a_j,\qquad
 (c_1,c_2)=(C,0),\qquad (\bar c_1,\bar c_2)=(0,0).
\]
With $\eps g$ the physical slow field, the same prescription gives
$d_i=\partial_r g_i$ at fixed $s$ and
$e_{ij}=\partial_{s_j}g_i+d_i\alpha_j$.
In particular
\begin{equation}\label{eq:frozen}
 \bar d_1=\int_0^1
 \left.\partial_r[W(r+z+y-4C)]\right|_{r=y=z=0}\dd\phi
 =\int_0^1(1-4C^2)\,\dd\phi=-1 .
\end{equation}
We also obtain $\bar d_2=0$ and the two rows $(1,1)$ and $(0,-1)$
of $(\bar e_{ij})$. One way to realize these coefficients is to hold
$r,y,z$ fixed and average their three equations in \eqref{eq:bad}
over the reference phase. We obtain
\begin{equation}\label{eq:falsemean}
 \dot r=y+r^2,\qquad \dot y=\eps(-r+z+y),\qquad
 \dot z=\eps(\mu-z).
\end{equation}
This system also has a transverse type II exchange, now with a
negative strong eigenvalue. On $z=\mu$ the equilibrium satisfies
$y=-r^2$ and $\mu=r+r^2$. The trace is $2r+\eps$ and the determinant
is $\eps(1+2r)$. For $0<\eps<1$ the trace passes through zero at
$r=-\eps/2$, where the determinant is positive.

To check nondegeneracy, let $u,v$ be the deviations in $r,y$ from
this equilibrium. With $w=(\eps u-v)/\omega$ and
$\omega^2=\eps(1-\eps)$ the planar equations at the crossing become
\[
 \dot u=-\omega w+u^2,\qquad
 \dot w=\omega u+(\eps/\omega)u^2 .
\]
In polar coordinates $(R,\theta)$ write $k=\eps/\omega$ and
$(c,s)=(\cos\theta,\sin\theta)$. Then
$\dot R=R^2 A$, $\dot\theta=\omega+R B$ with
$A=c^2(c+ks)$ and $B=c^2(kc-s)$. The means of $A$ and $AB$ are
zero and $k/4$, respectively. Expanding $\dd R/\dd\theta$ through
degree three and integrating from $R(0)=R_0$, we find
\begin{equation*}\tag{3.4a}\label{eq:turn-cubic}
 [R_0^3]\,R(2\pi) =
 \left(\int_0^{2\pi}\frac A\omega\,\dd\theta\right)^2
 -\int_0^{2\pi}\frac{AB}{\omega^2}\,\dd\theta
 =-\frac{2\pi k}{4\omega^2}.
\end{equation*}

Since $k\ne0$, the cubic is nonzero and the Hopf bifurcation is
nondegenerate.

On the actual family of fast cycles the time element is
$\dd\phi/W$. When we differentiate the first drift along this
family we must also differentiate the weight $1/W$. This gives
\begin{equation}\label{eq:correct}
 \left.\frac{\dd}{\dd r}\right|_{r=0}
 \int_0^1 \frac{(1+r C)(r+z-r^2-4C)}{1+rC}\,\dd\phi=1
 \quad (z=0).
\end{equation}
At a zero of the drift, dividing by the period cannot change this sign.

Equation \eqref{eq:falsemean} illustrates one averaging prescription
and leaves some remainders in \cite[(2.4)]{Vo} unspecified.
Proposition~\ref{prop:bad} holds independently of how one chooses
these remainders. Even the constant speed $W=1$ in \eqref{eq:bad}
gives the same obstruction. Varying the speed explains how one can
misidentify the oscillatory sign.

\subsection{The sign from one reference cycle}
The correction in \eqref{eq:correct} has a general form. In the
original section coordinates $(r,s)$ of \eqref{eq:fold}, let
$\mathcal B(r,s)$ be the integral of $g$ up to the next layer
return at $\mu=0$, including for initial points off the cycle
surface. At the fold we have
\begin{equation}\label{eq:sign}
 \boxed{\displaystyle a=-D_s\,\partial_r\mathcal B.}
\end{equation}
Here $D_s$ is the row of slow derivatives of the scalar displacement
$D$. To prove the formula, follow the curve $D=0$ at fixed $z$.
At the fold $s_x=0$ and $r_x=1/D_{rr}$. Differentiating $D=0$ twice
along this curve gives $D_s s_{xx}=-1/D_{rr}$. Both $D_s$ and $y_s$
annihilate the tangent to the projected fold. Since $y_s s_{xx}=-1$,
we obtain $y_s=D_{rr}D_s$. Finally, differentiating the first drift
gives $-a=U_x=y_s\,\partial_r\mathcal B/D_{rr}$, proving \eqref{eq:sign}.

We can evaluate both factors on the reference cycle alone. Let
$t$ be reference time modulo $T_0$ and write $X=\Gamma(t)+q(t)r$
with unit normal $q$. For $v=|\Gamma'|$ and $p=\Gamma'/v$, define
the following functions along the reference orbit.
\[
 \alpha_0=q^T D_X f\, q,\qquad
 \chi_0=\frac{p^T D_X f\,q-p^T q'}{v},\qquad
 \Phi(t)=\exp\left(\int_0^t\alpha_0(u)\,\dd u\right).
\]
Here primes mean differentiation in reference time. In physical time
the phase speed is
$\nu=p^T f(\Gamma+qr,s,0,0)/(v+r p^T q')$.
It equals one at the reference orbit and $\nu_r=\chi_0$ there.
Since $q^T q'=0$, the radial equation in reference time is
$r'=q^T f/\nu$. Its linear solution satisfies $\Phi(T_0)=1$.
We use variation of constants in this equation and differentiate
$g/\nu$ in the slow integral. With all integrals taken from $0$ to
$T_0$, we obtain
\begin{equation}\label{eq:normal-integrals}
 \begin{aligned}
 D_s&=\int\Phi^{-1} q^T D_s f\,\dd t,\\
 D_{rr}&=\int\Phi\bigl(q^T D_X^2 f[q,q]-2\chi_0\alpha_0\bigr)\,\dd t,\\
 \partial_r\mathcal B&=\int\Phi\bigl(D_X g\,q-\chi_0 g\bigr)\,\dd t .
 \end{aligned}
\end{equation}
In particular the last term in \eqref{eq:normal-integrals} need
not average to zero when the drift itself does. In \eqref{eq:bad}
we have $\alpha_0=0$, $\chi_0=C$ and $\Phi=1$. The contribution
of $-\chi_0 g_1$ is $2$, exactly the difference between
\eqref{eq:correct} and \eqref{eq:frozen}.

\section{The periodic orbit and its multipliers}\label{sec:spectrum}

We begin the proof of Theorem~\ref{thm:main} with two implicit
equations. To continue the periodic orbit through the fold, we
divide the slow displacements by $\eps$. To locate a crossing of
the unit circle, we first separate one real multiplier and then
study the product of the other two. For $a<0$ we shall also need
a direct argument to exclude other compact invariant sets.

\subsection{Continuation across the fold}\label{sec:continuation}
Extend $x$ smoothly off $\mc_\mu$ on the section. For example,
$\log(1+D_r(r,s,\mu))$ is such an extension by \eqref{eq:fold}.
In $u=(x,y,z)$ coordinates the return has the form
\begin{equation}\label{eq:P}
 P(u)=u+\diag(1,\eps,\eps)K(u,\mu,\eps),\qquad K=(F,G,H)^T.
\end{equation}
We suppress the parameters on $P$ when there is no ambiguity.
By smooth dependence and transversality, the return time and map
are smooth on a fixed neighbourhood. The two slow displacements
vanish identically at $\eps=0$, so their quotients by $\eps$ are
smooth there. In fact $G,H$ are the integrals of $D_s(y,z)g$ along
the actual trajectory up to the return.

A subscript $0$ in \eqref{eq:P} denotes evaluation at $\eps=0$
with $\mu$ still free. On $y=m(x,z,\mu)$ we have
\begin{equation}\label{eq:matching}
 F_0=0,\qquad (F_0)_x=e^x-1,\qquad (G_0,H_0)=(U,V).
\end{equation}
The derivative of a scalar map at a fixed point is invariant under
a change of coordinate, which explains the middle equality.
Differentiating it along the surface at the origin gives
$(F_0)_{xx}=1$ since $m_x=0$ there. Differentiating the first
equality twice gives $(F_0)_{xx}+(F_0)_y m_{xx}=0$ at the same point.
Thus $(F_0)_y=1$ by \eqref{eq:surface}. With $d=(G_0)_y(0)$ and
$j=(H_0)_y(0)$ we obtain
\begin{equation}\label{eq:DK}
 D_u K(0,0,0)=
 \begin{pmatrix}0&1&0\\-a&d&e\\0&j&\beta\end{pmatrix}.
\end{equation}
The determinant is $a\beta\ne0$, so the implicit function theorem
gives a unique local solution $u_*$ of $K=0$. For $\eps>0$ this
system is equivalent to the fixed point equation. At $\eps=0$
its last two equations select the ordinary branch on the surface.

To evaluate \eqref{eq:shift} we differentiate $K=0$ and then take
the derivative of the log determinant along $u_*$. Writing
$A(u,\mu,\eps)=D_u P_{\mu,\eps}(u)$ and evaluating the right-hand
sides at $(0,0,0)$, we obtain
\begin{equation}\label{eq:Seps}
 u_{*,\eps}=-(D_u K)^{-1}\partial_\eps K,\qquad
 S_\eps=\tr\bigl[A^{-1}(\partial_\eps A+D_u A[u_{*,\eps}])\bigr].
\end{equation}
For a fixed section $h=0$, let $\Phi$ denote the flow starting at
the section point with coordinates $u$. The return time satisfies
\[
 h(\Phi(T_{\rm ret},u,\mu,\eps))=0 .
\]
At each differentiation the coefficient of the highest derivative
of $T_{\rm ret}$ is $\dd h(\dot\Phi)\ne0$. We can therefore solve
successively for the return-time derivatives. The chain rule for
$F$ and the two integrals in \eqref{eq:P} includes the corresponding
endpoint terms. This calculation uses only the reference cycle and
derivatives of its flow through order two. Alternatively, the
tangential multiplier is one, so the full variational determinant
over a period gives
\begin{equation*}\tag{4.4a}\label{eq:div-four}
 S=\int_0^{T_{\rm ret}}\bigl(\tr D_X f+\eps\tr D_s g\bigr)\,\dd t .
\end{equation*}

\subsection{Removing the weak real multiplier}
Set $M=DP(u_*)-\Id$. A multiplier of the form $1+\eps b$ is determined
by the smooth equation
\begin{equation}\label{eq:weak}
 0=\det\bigl(D_u K(u_*,\mu,\eps)-\diag(\eps b,b,b)\bigr).
\end{equation}
For $\eps>0$ the determinant equals $\eps^{-2}\det(M-\eps b\Id)$.
At $(\mu,\eps)=(0,0)$ it reduces to $a(\beta-b)$, with a simple
root at $b=\beta$. Hence there is a smooth solution $b=b(\mu,\eps)$
near $\beta$, and $\lambda_3=1+\eps b$. Subtracting one from each of
the other two multipliers gives the roots of
$\zeta^2-\sigma\zeta+\pi_2=0$, where
\begin{equation}\label{eq:quad}
 \sigma=F_x+\eps(G_y+H_z-b),\qquad
 \pi_2=\eps\frac{\det D_u K}{b}
      =\eps\bigl(a+O(|\mu|+\eps)\bigr),
\end{equation}
with all derivatives evaluated on the branch. We used the trace
of $M$ for the sum and $\det M=\eps^2\det D_u K$ for the product.
If $a<0$ then $\pi_2<0$, so the roots are real and have opposite
signs. In particular no local Neimark--Sacker crossing can occur
on the one-turn branch.

\subsection{Isolation for the real sign}\label{sec:isolation}
For $a<0$ we need isolation in a tube of fixed size even as all
three multipliers tend to one. We first pass from the flow to the
section. By transversality and compactness we can choose a phase
in the tube that increases at strictly positive speed and is zero
on the chosen section. This remains true for small changes of the
parameters. Every nonempty compact invariant set in a sufficiently
small tube therefore meets the section in a nonempty compact set
invariant under both the return and its inverse.

\bhead{Step 1. Bounds on the slow coordinates}
If isolation fails, there is a sequence of such section sets
different from $\{u_*\}$ in shrinking tubes with
$(\mu,\eps)\to0$, $\eps>0$. On each set let $m_0>0$ be the maximum
of $\|u-u_*\|_\infty$. Write the deviations along any complete orbit
as $(X_n,Y_n,Z_n)$, and let $\Delta$ denote forward difference.
By \eqref{eq:DK}, uniformly over the set,
\[
 \Delta X_n=Y_n+o(m_0),\qquad
 |\Delta Y_n|+|\Delta Z_n|=O(\eps m_0).
\]
Over $N=\lceil\eps^{-1/2}\rceil$ iterates, $Y$ varies by at most
$O(N\eps m_0)$, while $|X_{n+N}-X_n|\le2m_0$. Summing the first
equation and dividing by $N$ therefore gives
\[
 |Y_n|\le 2m_0/N+O(N\eps m_0)+o(m_0)=o(m_0).
\]
Thus $\Delta X_n=o(m_0)$. Since $H_x(0,0,0)=0$, the remaining
slow equation reads $Z_{n+1}=(1+\eps\beta)Z_n+o(\eps m_0)$.
By invariance, $Z_{n+1}$ and $Z_n$ have the same supremum norm
on the set. The reverse triangle inequality now gives
$\eps|\beta|\sup|Z|=o(\eps m_0)$. Since $\beta\ne0$, both slow
coordinates are $o(m_0)$.

\bhead{Step 2. An extremum of the fast coordinate}
For all sufficiently large indices in the sequence, some point
satisfies $\sigma_0 X_0=m_0$ with $\sigma_0\in\{1,-1\}$. Its
predecessor satisfies $\sigma_0 X_{-1}=m_0+o(m_0)$. We compare the
two successive increments of $X$. With bars denoting averages of
derivatives along the segment from $u_{-1}$ to $u_0$, we have
\[
 \Delta X_0=(1+\overline{F_x})\Delta X_{-1}
 +\eps\bigl(\overline{F_y}G(u_{-1})+\overline{F_z}H(u_{-1})\bigr).
\]
The first term has nonnegative product with $\sigma_0$, since
$\sigma_0\Delta X_{-1}\ge0$ and $\overline{F_x}=o(1)$.
By \eqref{eq:DK}, $\overline{F_y}=1+o(1)$, $\overline{F_z}=o(1)$,
$G(u_{-1})=-aX_{-1}+o(m_0)$ and $H(u_{-1})=O(m_0)$. Consequently
$\sigma_0\Delta X_0\ge\eps(-a+o(1))m_0>0$, contrary to
$\sigma_0 X_1\le m_0$. The periodic orbit itself stays in the tube
by smooth dependence.

\subsection{The crossing for the oscillatory sign}
Suppose $a>0$. We first locate the parameter where the remaining
two multipliers have product one, using its logarithm
\begin{equation}\label{eq:pair}
 \Psi(\mu,\eps)=S(\mu,\eps)-\log(1+\eps b)
                =\log(1+\sigma+\pi_2).
\end{equation}
By \eqref{eq:matching}, $\Psi(\mu,0)=x_*(\mu,0)$. At the origin
we thus have $\Psi_\mu=\rho$ and $\Psi_\eps=S_\eps-\beta$.
Since $\rho\ne0$, the equation $\Psi=0$ has a unique smooth local
solution $\mu=\mub(\eps)$ with expansion \eqref{eq:shift}.

On this curve $\sigma=-\pi_2$ and $\pi_2=a\eps+O(\eps^2)$, so
$\sigma^2-4\pi_2<0$ for small $\eps>0$. The two multipliers are
therefore conjugate and have modulus one. Here
$\pi_2=|\lambda-1|^2=2-2\cos(\arg\lambda)$ and
$\partial_\mu\log|\lambda|=\partial_\mu\Psi/2$.
This proves \eqref{eq:spec}. In particular $\lambda^k\ne1$ for
$1\le k\le4$ for all sufficiently small positive $\eps$.
Smooth dependence of $u_*$, the flow and the return time gives the
orbit and period bounds in Theorem~\ref{thm:main} over a full turn.

For the nonlinear analysis put
\begin{equation}\label{eq:scalepar}
 \eps=\delta^2,\qquad \mu=\mub(\delta^2)+\delta^2 v .
\end{equation}
Uniformly for bounded $v$, the discriminant in \eqref{eq:quad} is
$-4a\delta^2+O(\delta^4)$ and
$\Psi=\delta^2 v(\rho+O(\delta^2))$. Hence \eqref{eq:quad} and
\eqref{eq:pair} imply
\begin{equation}\label{eq:Fx}
 F_x(u_*,\mu,\delta^2)=\delta^2(\rho v-d-a)+O(\delta^4).
\end{equation}
In particular, the term $-a$ comes from the product $\pi_2$ of
the two displacements. Both $\sigma$ and $\pi_2$ contribute at
order $\delta^2$.

\section{Averaging the exact return near a centre}\label{sec:avg}

For $a>0$ the two scales in \eqref{eq:spec} are
$\arg\lambda\asymp\sqrt\eps$ and $|\lambda_3-1|\asymp\eps$.
Although the third coordinate changes more slowly than the angle,
its response to a change in amplitude contributes to the cubic.
We therefore compute the drift in all three coordinates before
restricting the return to a centre manifold.

\subsection{The first two orders of the scaled map}
With \eqref{eq:scalepar} in force write
\begin{equation}\label{eq:scales}
 (x,y,z)=u_*+(\delta R,\delta^2 Y,\delta^2 Z).
\end{equation}
Let $Q$ denote the return $P$ in these coordinates. In addition
to $d=(G_0)_y(0)$ and $j=(H_0)_y(0)$ from \eqref{eq:DK}, we use
the following derivatives at the origin.
\[
 \alpha=(F_0)_{xy},\quad \chi=\tfrac16(F_0)_{xxx},\quad
 g_2=\tfrac12(G_0)_{xx},\quad h_2=\tfrac12(H_0)_{xx}.
\]
On $z=\mu=0$ the surface is $y=-x^2/2+O(x^3)$. Comparing the quadratic
terms in \eqref{eq:matching} gives
\begin{equation}\label{eq:cancel}
 3\chi-\alpha/2=1/2,\qquad
 g_2-d/2=\gamma,\qquad h_2-j/2=\eta .
\end{equation}
Also $(F_0)_{xz}=0$ since $(F_0)_x(0,0,z,\mu)=0$.

We allow both signs of $\delta$ to track the parity of the cubic
in Section~\ref{sec:cubic}. The map $Q$ extends smoothly through
$\delta=0$ with expansion
\begin{equation}\label{eq:scaled}
 Q=\Id+\delta W+\delta^2\bigl(\tfrac12 DW\,W+N\bigr)+O(\delta^3)
\end{equation}
where, with $D_1=d+a/2$,
\begin{equation}\label{eq:WN}
 \begin{aligned}
 W&=(Y+R^2/2,-aR,0)^T,\\
 N_R&=(\rho v-D_1)R+(\alpha-1/2)RY+(\chi-1/4)R^3,\\
 N_Y&=D_1 Y+eZ+(g_2+a/4)R^2,\\
 N_Z&=jY+\beta Z+h_2 R^2 .
 \end{aligned}
\end{equation}
To verify the expansion, we evaluate the scaled displacements
$F/\delta,G,H$ at \eqref{eq:scales}. All three have zero constant
term. Since $u_*=O(\delta^2)$, the coefficient of
$\delta^2$ in $F/\delta$ is $(\rho v-d-a)R+\alpha RY+\chi R^3$
by \eqref{eq:Fx}. The corresponding coefficients in $G,H$ are
$dY+eZ+g_2R^2$ and $jY+\beta Z+h_2R^2$. We want the part of this
displacement that differs from the time-$\delta$ map of $W$. The
second Taylor coefficient of the flow map is $DW\,W/2$. Subtracting
it gives $N$ in \eqref{eq:WN}.

\subsection{A first integral and the two averaged drifts}
The planar part of $W$ has a centre. In fact, with $E=\exp(Y/a)$,
\begin{equation}\label{eq:I}
 I=\tfrac14\bigl(E(R^2+2Y-2a)+2a\bigr),\qquad
 \dd I=\tfrac E2\left(R\,\dd R+
             \frac{Y+R^2/2}{a}\,\dd Y\right)
\end{equation}
satisfies $\dd I(W)=0$, and $4I=R^2+Y^2/a+O(|(R,Y)|^3)$.
We write $\av{\cdot}$ for the time average on a small oval of $W$.
To extend this average smoothly to the centre, we choose a complex
coordinate $w$ in which the motion on each oval is a uniform rotation.
Leaving $Z$ unchanged, we obtain
\begin{equation}\label{eq:w}
 \begin{aligned}
 I&=|w|^2, & w&=\tfrac12(R+Y/(\ii\sqrt a))+O(|(R,Y)|^2),\\
 W&=(\ii\Omega(I)w,0), & \Omega(0)&=\sqrt a .
 \end{aligned}
\end{equation}
By the Morse lemma we may first write $I=|\xi|^2$ with the linear
part in \eqref{eq:w}. Write $\xi=u+\ii v$. Tangency to the circles
implies $\dot u(u,0)=\dot v(0,v)=0$. Smooth division gives
$\dot u=-v\nu_1$ and $\dot v=u\nu_2$. Since $u\dot u+v\dot v=0$,
the two factors agree by continuity. Thus $\dot\xi=\ii\nu(\xi)\xi$
with $\nu$ smooth and positive near zero.

Define $1/\Omega$ as the rotation average of $1/\nu$. Restriction
to a diameter gives a smooth even function, so the average is smooth
in $|\xi|^2$ up to zero. We can now solve
$\partial_\theta A=\Omega/\nu-1$ with zero mean. Indeed, for any
smooth $k$ of zero rotation average, a mean-zero angular primitive is
$(2\pi)^{-1}\int_0^{2\pi}(t-\pi)k(e^{\ii t}\xi)\,\dd t$,
as one sees by integration by parts. The new coordinate
$w=e^{\ii A}\xi$ has angular velocity $\nu(1+\partial_\theta A)=\Omega$,
as required in \eqref{eq:w}. Thus on each oval the time average
along $W$ is the uniform average in $\arg w$.

The time-$\delta$ flow of $W$ preserves both $I$ and $Z$. Their
drifts at order $\delta^2$ in \eqref{eq:scaled} are therefore
$\dd I(N)$ and $N_Z$. These expressions still involve derivatives
off the cycle surface. In computing their rotation averages in
\eqref{eq:w}, we shall see how these derivatives cancel. In particular,
the quantities $g_2,d$ and $h_2,j$ enter the averages only through
$g_2-d/2=\gamma$ and $h_2-j/2=\eta$.

\begin{lemma}\label{lem:means}
The averaged drifts are
\begin{equation}\label{eq:means}
 \begin{aligned}
 \av{\dd I(N)}
   &=\tfrac12(\rho v+eZ/a)\av{ER^2}
        +\frac{\gamma}{6a}\av{ER^4},\\
 \av{N_Z}&=\beta Z+\eta\av{R^2}.
 \end{aligned}
\end{equation}
As $I\downarrow0$,
\begin{equation}\label{eq:moments}
 \av{R^2}=2I+O(I^2),\quad \av{ER^2}=2I+O(I^2),\quad
 \av{ER^4}=6I^2+O(I^3).
\end{equation}
\end{lemma}

\begin{proof}
Since $R$ returns to its initial value on each oval,
$\av{\dot R}=0$ and hence $\av Y=-\av{R^2}/2$.
Substitution in $N_Z$ gives the second equation in \eqref{eq:means}.

For the first equation we use $\dot E=-ER$ along $W$.
Averaging the derivatives of $ER,ER^3,ERY$ in turn gives
\begin{align*}
 \av{EY}&=\tfrac12\av{ER^2},&
 \av{ER^2Y}&=-\tfrac16\av{ER^4},\\
 \av{EY^2}&=a\av{ER^2}+\tfrac12\av{ER^2Y}.
\end{align*}
Substituting these identities in \eqref{eq:WN} and \eqref{eq:I},
we find that the coefficient of $\av{ER^2}$ in $2\av{\dd I(N)}$
is $\rho v+eZ/a$. The coefficient of $\av{ER^4}$ is
\[
 \chi-\tfrac14-\frac{\alpha-1/2}{6}
 -\frac{D_1}{6a}+\frac{g_2+a/4}{3a}
 =\frac{\gamma}{3a},
\]
by \eqref{eq:cancel}. Finally, $R=w+\bar w+O(|w|^2)$ and
$E=1+O(|w|)$. Only equal powers of $w$ and $\bar w$ survive
rotation averaging. The coefficients of $w\bar w$ in $(w+\bar w)^2$
and of $w^2\bar w^2$ in $(w+\bar w)^4$ are $2$ and $6$, respectively.
This proves \eqref{eq:moments}.
\end{proof}

\subsection{Control in both the step size and the radius}
For fixed $\delta$, however small, an error estimated only in powers
of $\delta$ could dominate the cubic drift on a sufficiently small
circle. We also need high-order vanishing in the spatial variables.
We choose the orders below for the estimates in Section~\ref{sec:circles}.

\begin{lemma}\label{lem:normal}
There are smooth local changes of coordinates in $(w,Z)$ fixing the
origin and equal to the identity at $\delta=0$ such that the transformed
map is
\begin{equation}\label{eq:eqmap}
 (w,Z)\longmapsto
 \bigl(w A(I,Z,v,\delta),\ Z+\delta^2 B_1(I,Z,v,\delta)\bigr)
       +\delta^6\mathcal R(w,Z,v,\delta).
\end{equation}
Here $I=|w|^2$ in the new coordinates.
The spatial derivatives of $\mathcal R$ through order nine vanish at
$(w,Z)=0$. The functions are smooth, and
\begin{equation}\label{eq:CA}
 A=1+\ii\delta\Omega(I)+O(\delta^2),\qquad
 |A|^2=1+\delta^2 C_1(I,Z,v,\delta).
\end{equation}
At $\delta=0$ we have
\begin{equation}\label{eq:limitAB}
 I C_1(I,Z,v,0)=\av{\dd I(N)},\qquad
 B_1(I,Z,v,0)=\av{N_Z}.
\end{equation}
\end{lemma}

\begin{proof}
We normalize first with respect to $\delta$ and then with respect to
$(w,Z)$. We use the same letters for the variables after each change.

\bhead{Step 1. Averaging by rotations}
Write $u=(w,Z)$, $Ju=(\ii w,0)$ and $S_\theta=\exp(\theta J)$.
For a vector function $K$, let $\mathcal P K$ be the mean of
$S_{-\theta}K(S_\theta u)$ over $0\le\theta\le2\pi$.
The operator
\[
 \mathcal D K=DK(u)Ju-JK(u)
\]
has a smooth inverse on the space $\mathcal P K=0$.
For $\mathcal P K=0$ the angular primitive is
\[
 (\mathcal D^{-1}K)(u)=\frac1{2\pi}
 \int_0^{2\pi}(t-\pi)S_{-t}K(S_tu)\,\dd t .
\]
The homological operator for $W=\Omega Ju$ is
\[
 \mathcal L K=DK\,W-DW\,K
             =\Omega\mathcal D K-\mathcal B K,\qquad
 \mathcal B K=(\dd\Omega(K))Ju .
\]
Here $\mathcal B^2=0$ since $\dd\Omega(Ju)=0$. The operator $\mathcal B$
commutes with rotations and multiplication by $\Omega$, hence with
$\mathcal D$ and its inverse on the zero-mean subspace.
Thus $\mathcal L$ is invertible there, with inverse
$(\Omega\mathcal D)^{-1}+(\Omega\mathcal D)^{-2}\mathcal B$.
These operations preserve vanishing at the origin.

For $k=2,\dots,5$, let $F_k$ denote the current coefficient of
$\delta^k$. The change
$u_{\rm old}=u_{\rm new}+\delta^{k-1}K(u_{\rm new})$
replaces $F_k$ by $F_k-\mathcal L K$ without changing lower orders.
We solve $\mathcal L K=(\Id-\mathcal P)F_k$ with $\mathcal P K=0$,
so the new coefficient is $\mathcal P F_k$.

At order two we must interpret the flow term $DW\,W/2$ in
\eqref{eq:scaled} in the coordinates \eqref{eq:w}. The return
and the time-$\delta$ map of $W$ agree through order one. Hence
under a fixed coordinate change their difference at order two
transforms as the vector field $N$. Since $I,Z$ are rotation
invariant, their drifts after averaging are exactly \eqref{eq:limitAB}.

\bhead{Step 2. Normalizing the spatial Taylor polynomial}
The part of the map that fails to commute with rotations is now
$O(\delta^6)$ in every fixed smooth norm. We subtract the identity
from the linear part and divide by $\delta$. At $\delta=0$ this
matrix has simple eigenvalues $\ii\sqrt a,-\ii\sqrt a,0$. For small
$\delta$ it differs from a rotation-equivariant matrix by
$O(\delta^5)$. We apply its three spectral projections to the
corresponding coordinate vectors, choosing conjugate vectors for
the pair. The resulting smooth real change $\Id+O(\delta^5)$
diagonalizes the linear part in $(w,\bar w,Z)$. Since the map
differs from the identity by $O(\delta)$, conjugation changes it
only by $O(\delta^6)$.

Let $\lambda,\bar\lambda,\lambda_3$ be the resulting diagonal entries
of the map. For a monomial $w^p\bar w^q Z^l$ in a component of
rotation weight $m=1,-1,0$, respectively, the divisor for polynomial
conjugacy is
\begin{equation}\label{eq:divisor}
 \lambda^p\bar\lambda^q\lambda_3^l-\lambda_{\rm out}
   =\ii\sqrt a\,(p-q-m)\delta+O(\delta^2).
\end{equation}
We remove only monomials with $p-q\ne m$, proceeding by degree
from two through nine. At degree two their coefficients are
$O(\delta^6)$. Division by \eqref{eq:divisor} gives a smooth
polynomial change of order $O(\delta^5)$, since the coefficient
of $\delta$ in the divisor is nonzero. Conjugation leaves lower
spatial degrees unchanged and alters the full map by $O(\delta^6)$.
Thus the same estimate holds at the next degree, completing the
induction.

The rotation average of the final map is the first term of
\eqref{eq:eqmap}. To check smoothness in $I$, we restrict to real $w$.
The last component is even, and the first is odd, so its quotient
by $w$ is smooth and even. The difference between the map and its
average is divisible by $\delta^6$. Its spatial Taylor coefficients
through degree nine vanish for every $\delta$ and still vanish after
smooth division. Finally \eqref{eq:CA} follows from the first-order
term in \eqref{eq:scaled}.
\end{proof}

\subsection{The cubic coefficient}\label{sec:cubic}
We first compute the effect of the weak direction on the averaged
drift. We then identify the resulting derivative with a coefficient
of the exact return.

\bhead{Step 1. The response of the weak coordinate}
For the equivariant part of \eqref{eq:eqmap}, the map on $(I,Z)$ is
\begin{equation}\label{eq:base}
 (I,Z)\longmapsto(I,Z)+\delta^2\bigl(I C_1(I,Z,v,\delta),
                                      B_1(I,Z,v,\delta)\bigr).
\end{equation}
At the fixed point $B_1(0,0,v,\delta)=0$. Since
$\partial_Z B_1(0,0,0,0)=\beta\ne0$, the equation of zero
$Z$-displacement, $B_1=0$, has a smooth solution
$Z=\psi(I,v,\delta)$ with $\psi(0,v,\delta)=0$. We evaluate the
radial drift along this graph and write
\[
 C_*(I,v,\delta)=C_1(I,\psi(I,v,\delta),v,\delta).
\]
By \eqref{eq:means}--\eqref{eq:moments}, at $v=\delta=0$,
\begin{equation}\label{eq:reduced}
 \psi_I=-2\eta/\beta,\qquad
 \partial_I C_*(0,0,0)=\frac{\gamma}{a}
                   +\frac{e}{a}\frac{-2\eta}{\beta}=2L ,
\end{equation}
where $\psi_I$ is evaluated at $I=0$. The first term in the
derivative of $C_*$ is the contribution at fixed $Z$. The second
is the change through $Z=\psi(I,v,\delta)$. We also have
\begin{equation}\label{eq:Cv}
 C_*(0,v,\delta)=v\bigl(\rho+O(\delta^2)\bigr)
\end{equation}
by \eqref{eq:pair}, because $|A(0,0,v,\delta)|^2=\exp\Psi$.

\bhead{Step 2. The quadratic term on the centre manifold}
At the critical parameter we need only the slope of the graph used
in \eqref{eq:reduced}. Fix $\delta>0$ and set $v=0$. The centre
manifold of the full map \eqref{eq:eqmap} has the expansion
\begin{equation}\label{eq:cm}
 Z=\psi_I(0,0,\delta)|w|^2+O(|w|^3).
\end{equation}
In the quadratic invariance equation the coefficients of
$w^2,\bar w^2$ have zero forcing. Their multipliers have modulus
one, whereas the real normal multiplier has modulus different from
one. Both coefficients therefore vanish. For the coefficient $k$
of $|w|^2$ we have $\partial_I B_1+k\partial_Z B_1=0$ at the origin
because $|A|=1$ there. This is exactly the equation for $\psi_I$,
which proves \eqref{eq:cm} without a uniform centre manifold estimate.

The remainder has no terms through degree three. After restriction
to the centre manifold the map has no quadratic terms, and its only
cubic term is resonant. By \eqref{eq:CA} the real radial coefficient
is exactly $\delta^2\partial_I C_*(0,0,\delta)/2$.

\bhead{Step 3. Normalization and parity}
To use the normalization of Theorem~\ref{thm:main}, we follow the
right eigenvector for $w$ through the inverse changes of coordinates.
Write its $x$ component as $\delta\kappa(\delta)$. By
\eqref{eq:scales}, \eqref{eq:w} and Lemma~\ref{lem:normal},
$\kappa$ is smooth with $\kappa(0)=1$. Multiplying the complex
coordinate by $\delta\kappa$ divides the radial coefficient by
$\delta^2|\kappa|^2$. Hence
\begin{equation}\label{eq:exactL}
 \ell(\delta^2)=
 \frac{\partial_I C_*(0,0,\delta)}{2|\kappa(\delta)|^2}.
\end{equation}
The right-hand side is smooth for signed $\delta$. Replacing
$\delta$ by $-\delta$ preserves the original map and interchanges
the critical eigenvalues. Their normalized eigenvectors are
conjugate, so they give the same real coefficient. The extension
is therefore even. By \eqref{eq:reduced} its value at zero is $L$,
and the error is $O(\delta^2)$, proving \eqref{eq:asym-l}.

For $L\ne0$, \eqref{eq:spec} and \eqref{eq:asym-l} verify the hypotheses
of the Neimark--Sacker theorem \cite[(NS.1)--(NS.3), multidimensional
case]{KS}. The critical pair is simple, and at $\mu=\mub(\eps)$ we have
\[
 |\lambda|=1,\quad \lambda^k\ne1\ (1\le k\le4),\quad
 |\lambda_3|\ne1,\quad \partial_\mu|\lambda|\ne0,\quad \ell\ne0 .
\]
The theorem gives a closed invariant curve on the side where
$(|\lambda|-1)\ell<0$, with $|\lambda|$ evaluated at the moving
fixed point. This proves the local bifurcation for each fixed $\eps$.
It remains to control the size of the parameter interval as $\eps$
tends to zero.

\section{A uniform interval of invariant tori}\label{sec:circles}

Two effects weaken the normal dynamics of a bifurcating circle.
Its radial expansion or contraction vanishes with its radius, and
the cubic coefficient may itself tend to zero with $\eps$. We
construct an invariant graph with estimates that allow for both
effects. The dependence of the period of $W$ on $I$ then determines
how the rotation number varies near the bifurcation.

To prove local uniqueness we bound the extrema of $I$ on the section
of any candidate torus in Section~\ref{sec:count}. This completes
the proof of Theorem~\ref{thm:main}. In Section~\ref{sec:cancel}
we use the same bounds when the two contributions to $L$ cancel.

\subsection{An invariant graph estimate}
Use the maximum norm on two normal coordinates and the associated
operator norms. Angles in this section are taken modulo $2\pi$.

\begin{lemma}\label{lem:graph}
Consider a smooth map on $\|u\|\le1$ over the circle,
\begin{equation}\label{eq:box}
  (\theta,u)\longmapsto
  (\theta+\theta_0+f_1(\theta,u),\ D_0 u+g_1(\theta,u)).
\end{equation}
Suppose $D_0$ is positive diagonal with entries in $[1/2,2]$ and
blocks $D_s,D_u$ satisfying
\[
 \|D_s\|,\ \|D_u^{-1}\|\le1-\nu,\qquad 0<\nu<1/2 ,
\]
where either block can be absent. There is an absolute $c_0>0$
such that if $\|f_1\|_{C^3}+\|g_1\|_{C^3}\le c_0\nu$, the map has
a $C^2$ invariant graph with orientation-preserving internal map.
Every full orbit contained in the box lies on this graph.
Its contracting and expanding normal dimensions are those of
$D_s$ and $D_u$.
\end{lemma}

\begin{proof}
We construct the graph and then check its normal dynamics.
Write $b_0=\|f_1\|_{C^3}+\|g_1\|_{C^3}$.

\bhead{Step 1. Graph transform}
For a function $h$ with supremum norm and Lipschitz constant at most
one, set
\[
 \Theta_h(\theta)=\theta+\theta_0+f_1(\theta,h(\theta)),\qquad
 g_h(\theta)=g_1(\theta,h(\theta)).
\]
The degree-one map $\Theta_h$ is increasing and bi-Lipschitz. Both
Lipschitz bounds are at most $1+O(b_0)$. We solve the invariance
equation forward in the stable block and backward in the unstable
block. An invariant graph is then a fixed point of
\begin{equation}\label{eq:graph}
 \begin{split}
 (\mathcal T h)_s&=(D_s h_s+g_{h,s})\circ\Theta_h^{-1},\\
 (\mathcal T h)_u&=D_u^{-1}(h_u\circ\Theta_h-g_{h,u}).
 \end{split}
\end{equation}
Both the supremum norm and the Lipschitz constant of $\mathcal T h$
are at most $1-\nu+O(b_0)$. To compare two graphs $h,k$, observe
that $\Theta_h$ and $\Theta_k$ differ by $O(b_0)\|h-k\|_\infty$
in supremum norm. The same bound holds for their inverses and for
$g_h,g_k$. Hence the contraction factor in supremum norm in
\eqref{eq:graph} is at most $1-\nu+O(b_0)$. All constants here are
absolute. For sufficiently small $c_0$ the transform maps the closed
Lipschitz ball into itself and has a unique fixed point there.

Suppose also that $h$ is $C^3$ with its second and third derivatives
bounded by one. The derivatives of orders two and three of $\Theta_h$,
its inverse and $g_h$ are all $O(b_0)$, by the chain rule and the
lower bound on $\Theta_h'$. In differentiating \eqref{eq:graph} to
order $j=2,3$, each term with a higher derivative of the inner map
is therefore $O(b_0)$. Thus
\[
 \|(\mathcal T h)^{(j)}\|_\infty
 \le (1-\nu)(1+O(b_0))^j+O(b_0)\le1
\]
after decreasing $c_0$. Starting from zero, the iterates are thus
bounded in $C^3$ and have a subsequence converging in $C^2$. Its
limit is the unique fixed graph by convergence in the supremum norm.

\bhead{Step 2. Normal dynamics}
For an orbit in the box let $\xi=u-h(\theta)$ and denote the next
deviation by $\xi'$. Invariance gives
$\xi'=D_0\xi+O(b_0)\|\xi\|$. On a full orbit we can estimate the
stable block forward and the unstable block backward. Taking the
supremum over all iterates in both estimates gives
$\sup\|\xi\|\le(1-\nu+O(b_0))\sup\|\xi\|$. The supremum is finite,
so $\xi=0$ throughout the orbit.

In coordinates $u-h(\theta)$ the normal derivative on the graph is
$D_0+\partial_u g_1-h'(\Theta_h)\partial_u f_1=D_0+O(b_0)$.
With a single block, either this matrix or its inverse is uniformly
contracting. In the mixed case the forward map takes the cone
$|u_s|\le |u_u|$ strictly inside itself and expands by at least
$1+\nu-O(b_0)$. The inverse has the corresponding property for
$|u_u|\le |u_s|$. In the forward cone, for example, we differentiate
the quotient $u_s/u_u$ to bound the derivative of the slope map
by $\|D_s\|\,\|D_u^{-1}\|+O(b_0)$. Thus slopes contract. Successive
images from the past determine an invariant expanding line, and
inverse images from the future determine an invariant contracting
line. The normal rates dominate the bounds $1+O(b_0)$ for the
tangent map and its inverse.
\end{proof}

\subsection{Balancing the two normal displacements}
We now use the exact radial derivative in \eqref{eq:exactL} to
estimate the parameter interval in terms of the cubic at each $\eps$.
This estimate will also apply to the higher-order test in
Section~\ref{sec:transfer}.

\begin{proposition}\label{prop:small-cubic}
At a simple type II crossing with $a>0$, put $\tau=|\ell(\eps)|$.
There are constants $c_2,\eps_0>0$ such that for
\begin{equation}\label{eq:small-wedge}
 0<\eps<\eps_0,\qquad
 0<|\mu-\mub(\eps)|<c_2\eps\tau^2,\qquad
 \rho\ell(\eps)(\mu-\mub(\eps))<0
\end{equation}
there is a bifurcating invariant $C^2$ circle on the section.
Its contracting normal dimension is the number of negative entries
in $(\ell(\eps),\beta)$, and the remaining normal directions expand.
\end{proposition}

\begin{proof}
We first find a circle for the equivariant part of the map. To
restore the remaining terms, we estimate their size relative to
the weaker of the two normal rates.

\bhead{Step 1. Squared radius}
By \eqref{eq:Cv} we can solve $C_*(s,v,\delta)=0$ for $v=V_*(s,\delta)$
near zero, with $V_*(0,\delta)=0$. We use smooth extensions from
$s=I\ge0$ for implicit functions at zero. By \eqref{eq:exactL},
\begin{equation}\label{eq:radius}
 \partial_s V_*(s,\delta)=
 -\frac{2|\kappa(\delta)|^2\ell(\delta^2)}{\rho+O(\delta^2)}
 + O(s).
\end{equation}
If $\tau=0$ the stated interval is empty. For $\tau>0$, choose
$k>0$ small and fixed. Since $\tau$ is bounded, on $0\le s\le k\tau$
the derivative has magnitude comparable to $\tau$ and sign
$-\operatorname{sgn}(\rho\ell)$. Thus $V_*$ is strictly monotone
there and $|V_*(k\tau,\delta)|$ is bounded below by a fixed positive
multiple of $\tau^2$. Its range covers the prescribed side of
$0<|v|<c_2\tau^2$ for some fixed $c_2>0$. The unique solution
$s_*\in(0,k\tau]$ of $V_*(s_*,\delta)=v$ satisfies
\begin{equation}\label{eq:s-bound}
 0<s_*\le k\tau,\qquad s_*\asymp |v|/\tau,\qquad
 Z_*=\psi(s_*,v,\delta)=O(s_*).
\end{equation}
Thus $(s_*,Z_*)$ is fixed by \eqref{eq:base}.

\bhead{Step 2. Normal eigenvalues}
The derivative of the displacement in \eqref{eq:base} at this fixed
point, divided by $\delta^2$, is
\begin{equation}\label{eq:normalmatrix}
 M_*=
 \begin{pmatrix}
 s_*\partial_I C_1 & s_*\partial_Z C_1\\
 \partial_I B_1 & \partial_Z B_1
 \end{pmatrix},\qquad
 \det M_*=s_*\partial_Z B_1\,\partial_I C_* .
\end{equation}
At $(\delta,s_*)=(0,0)$ the eigenvalues are $\beta$ and zero,
so they remain real and distinct nearby. We can choose a matrix
$M_0$ of eigenvectors of $M_*$ with $M_0$ and $M_0^{-1}$ uniformly
bounded. One eigenvalue stays close to $\beta$, as does
$\partial_Z B_1$. Dividing the determinant in \eqref{eq:normalmatrix}
by this eigenvalue, we see that the other eigenvalue has the sign
of $\partial_I C_*$ and magnitude comparable to $s_*|\partial_I C_*|$.
At the solution $\partial_I C_*=-\partial_v C_*\,\partial_s V_*$,
which has the sign of $\ell$ and magnitude comparable to $\tau$ by
\eqref{eq:radius}. The smaller eigenvalue in modulus is therefore
of order $s_*\tau$. In the eigenbasis, $\Id+\delta^2 M_*$
satisfies the diagonal bounds of Lemma~\ref{lem:graph} with
$\nu=c_1\delta^2s_*\tau$ for some fixed $c_1>0$.

\bhead{Step 3. Control of the angle and the normal errors}
The angle of rotation in the equivariant part of \eqref{eq:eqmap}
can already depend on $I$ at order $\delta$. To keep its variation
small compared with $\nu$, we work in a narrow box about the squared
radius in \eqref{eq:s-bound}. We set
\begin{equation}\label{eq:thick}
 \binom{I-s_*}{Z-Z_*}=h_0 M_0 u,\qquad
 h_0=\delta^2 s_*^2,\qquad \|u\|\le1,\qquad
 w=\sqrt I\,e^{\ii\theta}.
\end{equation}
The following estimates are in $C^3$ in $(\theta,u)$.
In this box $I\asymp s_*$ and $Z=O(s_*)$.
The variation of $\arg A$ from its value at the centre of the box
is $O(\delta h_0)$ by \eqref{eq:CA}. Taylor's formula in
\eqref{eq:base} bounds the nonlinear part in $u$ by $O(\delta^2 h_0)$.

Before changing the output coordinates, the term
$\delta^6\mathcal R$ in \eqref{eq:eqmap} is $O(\delta^6 s_*^5)$
in the same norms. Indeed, its spatial derivatives of orders
$j=0,1,2,3$ are $O(\delta^6 s_*^{(10-j)/2})$ including the prefactor.
Each differentiation of the input $(w,Z)$ through order three
gives a factor $O(\sqrt{s_*})$, since $h_0/s_*$ is bounded.

To estimate the angular error we take the argument of the ratio
of the complex output to $wA$. Here $|wA|\asymp\sqrt{s_*}$. For the normal error we divide by $h_0$ in passing
to $u$. Thus the perturbations in \eqref{eq:box} satisfy
\begin{equation}\label{eq:errors}
 \begin{aligned}
 \|f_1\|_{C^3}&=O(\delta h_0+\delta^6 s_*^{9/2}),\\
 \|g_1\|_{C^3}&=O(\delta^2 h_0+\delta^6 s_*^5/h_0).
 \end{aligned}
\end{equation}
With $h_0=\delta^2 s_*^2$, the sum of these bounds divided by $\nu$
is $O(\delta s_*/\tau)=O(\delta)$ uniformly by \eqref{eq:s-bound}.
We may therefore apply Lemma~\ref{lem:graph} to the exact return,
including the case of opposite normal stabilities. Away from $s_*=0$
the contraction is locally uniform, so the invariant graph depends
continuously on the parameters. On the resulting circle,
$I=s_*+O(\delta^2 s_*^2)$ and $Z=O(s_*)$ by \eqref{eq:thick}.
Hence at fixed $\delta$ the circle shrinks to the fixed point as
$v\to0$. The normal signs follow from \eqref{eq:normalmatrix}.
\end{proof}

\subsection{Rotation on the circle and suspension}\label{sec:suspension}
The dynamics on the circle of Proposition~\ref{prop:small-cubic}
depend on the rotation number. To see how it varies, we first
compute the change in frequency of the underlying centre.

\bhead{Frequency of the centre}
We claim that
\begin{equation}\label{eq:twist}
 \Omega'(0)=-1/(6\sqrt a).
\end{equation}
Along the field $W$ in \eqref{eq:WN}, $R$ satisfies $\ddot R+aR=R\dot R$.
Write $\theta=\arg w$ in \eqref{eq:w}, $u=R/\sqrt a$,
$b=2\sqrt{I/a}$ and $\omega_0=\Omega(I)/\sqrt a$. Using primes for
$\theta$ derivatives we have
\[
 \omega_0^2 u''+u=\omega_0 u u',\qquad
 u=b\cos\theta+b^2 u_2(\theta)+O(b^3),\qquad
 \omega_0=1+\sigma_2 b^2+O(b^4).
\]
The expansions are smooth by \eqref{eq:w}. At order two we have
$u_2''+u_2=-\sin(2\theta)/2$, so $u_2=\sin(2\theta)/6$ up to first
harmonics. At order three the $\cos\theta$ coefficient of
$(u_2\cos\theta)'$ is $1/12$. On the left the unknown periodic
term of order three contributes nothing to this harmonic, leaving
only $-2\sigma_2$. Thus $\sigma_2=-1/24$, proving \eqref{eq:twist}.

\bhead{Rotation number}
Let $\mathfrak r$ be the rotation number in turns of the map on
the circle. We choose the lift whose angular increment in radians
is close to $\arg\lambda$, where $\lambda$ is the critical multiplier
at the same $\eps$. Then
\begin{equation}\label{eq:rotation}
 2\pi\mathfrak r=\arg\lambda
       -\frac{\delta s_*}{6\sqrt a}+O\bigl(\delta s_*(s_*+\delta)\bigr).
\end{equation}
Indeed $\arg A=\delta\Omega(I)+O(\delta^2)$ smoothly. Its values
at $(s_*,Z_*,v)$ and $(0,0,0)$ differ by
$\delta(\Omega(s_*)-\Omega(0))+O(\delta^2s_*)$, since
$|v|+|Z_*|=O(s_*)$. By \eqref{eq:errors} the expansion in
\eqref{eq:rotation} thus holds pointwise for the angular increment
and hence for its asymptotic mean.

To see continuity of this mean, let $F$ be an increasing lift of
degree one. The maximum and minimum of $F^n(\theta)-\theta$ differ
by at most $2\pi$. The maximum is subadditive in $n$ and the minimum
superadditive. After division by $n$ they converge to the same mean
$2\pi\mathfrak r$, each with error at most $2\pi/n$. Since the
finite iterates depend continuously on $F$ in the uniform norm,
so does the mean. The graph of Proposition~\ref{prop:small-cubic}
varies continuously, and \eqref{eq:rotation} gives a continuous
limit at $s_*=0$.
After decreasing the constants in \eqref{eq:small-wedge}, the
rotation number is strictly below its limiting value. Fix $\eps$
for which \eqref{eq:small-wedge} is nonempty. On every open
subinterval of \eqref{eq:small-wedge} with endpoint $\mub(\eps)$,
continuity now gives both rational and irrational rotation numbers.
In the rational case there is a periodic orbit. In the irrational
case every orbit is dense on the circle by Denjoy's theorem for
$C^2$ orientation-preserving circle diffeomorphisms
\cite[Theorems~14.13, 15.1]{Milnor}.

\bhead{Suspension}
We have worked on a local section of the flow. Following the $C^2$
circle up to its first return gives an embedded surface by uniqueness
of the flow. This surface is the suspension of the circle map with
the positive smooth return time restricted to the circle.
The map preserves orientation by Lemma~\ref{lem:graph}. To obtain an
isotopy to the identity, we interpolate between $\theta$ and an
increasing lift $F(\theta)$, taking the interpolation constant near
both ends of the suspension coordinate. Thus the surface is a
two-torus. Periodicity and density of orbits pass to the suspension.

On the normal quotient the derivative of the return agrees with
that of the flow over a turn. Indeed, the return-time derivative
contributes only a vector tangent to the flow. Since the return
time on the circle is bounded above and bounded away from zero,
the asserted transverse stabilities follow.
For $L\ne0$, $\tau$ is bounded away from zero and $\ell$ has the sign
of $L$ by \eqref{eq:asym-l}. Hence \eqref{eq:small-wedge} contains
the interval \eqref{eq:wedge} for a fixed small $c>0$.

\subsection{Extrema of the squared radius and local uniqueness}\label{sec:count}
To prove uniqueness we must locate the section of an arbitrary
small invariant torus. We cannot assume that this section is a
graph. Instead we estimate the weak coordinate along each complete
orbit and then bound both extrema of the squared radius.

\begin{lemma}\label{lem:extrema}
Suppose $a>0$ at a simple type II crossing. For sufficiently small
$|v|$ and $\delta>0$, consider any embedded invariant $C^1$ torus
in the flow tube of Section~\ref{sec:isolation} whose section stays
in a sufficiently small fixed neighbourhood of zero in
\eqref{eq:eqmap}. Both extrema $s$
of $I$ on the section are positive and satisfy
\begin{equation}\label{eq:extrema}
             |C_*(s,v,\delta)|\le C\delta^4 s^{9/2}
\end{equation}
for a uniform constant $C$. At every point of the section,
\begin{equation}\label{eq:slaved}
 |Z-\psi(I,v,\delta)|\le C\bigl(I|C_*(I,v,\delta)|+\delta^4 I^5\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Write $\Delta$ for forward difference and
$\sigma_0=\operatorname{sgn}\beta$. We suppress $v,\delta$ in the
functions. Both estimates rest on the following comparison.
Suppose that two bounded nonnegative quantities $A_0,B_0$ along
a full orbit satisfy
\begin{equation}\label{eq:comparison}
 \sigma_0\Delta A_0\ge\delta^2(b_1 A_0-C_0B_0),\qquad
 |\Delta B_0|\le \alpha_1\delta^2(A_0+B_0)
\end{equation}
with fixed $b_1,C_0>0$ and sufficiently small $\alpha_1$.
We claim that $A_0\le K B_0$. Choose $K>1+4C_0/b_1$ and take
$\alpha_1$ so small that $K\alpha_1<b_1/4$. Then
\[
 \sigma_0\Delta(A_0-K B_0)\ge(\delta^2 b_1/2)(A_0-K B_0).
\]
If $A_0-K B_0$ were positive at any iterate, it would grow without
bound forward for $\sigma_0=1$ and backward for $\sigma_0=-1$.
This proves the comparison.

\bhead{Step 1. Excluding the fixed point}
We first take $A_0=|Z|$ and $B_0=I$. In \eqref{eq:eqmap} we have
$B_1=(\beta+o(1))Z+O(I)$ and $C_1=O(|v|+I+|Z|)$.
The remainder including its prefactor is
$O(\delta^6(I^5+|Z|^{10}))$. These bounds give
\eqref{eq:comparison} with $b_1=|\beta|/2$ and arbitrarily small
$\alpha_1$ on shrinking the neighbourhood. Hence $|Z|\le K I$,
so only the fixed point can have $I=0$.

The phase speed in Section~\ref{sec:isolation} is positive. The
invariant $C^1$ torus thus meets the section transversely in a
compact one-dimensional submanifold. If this submanifold contained
the fixed point, its tangent line there would lie in $Z=0$ because
$|Z|\le K|w|^2$. Invariance would give a real invariant line for
multiplication by $A(0,0,v,\delta)$. This is impossible since
$\Imag A(0,0,v,\delta)\ne0$ by \eqref{eq:CA}.

\bhead{Step 2. Distance from the graph of $\psi$}
We now take $A_0=|Z-\psi(I)|$ and
$B_0=I|C_*(I)|+\delta^4 I^5$. Since $|Z|\le K I$, the errors in
the $I,Z$ equations of \eqref{eq:base} are respectively
$O(\delta^6 I^{11/2})$ and $O(\delta^6 I^5)$. In particular,
\begin{equation}\label{eq:Idiff}
 \Delta I=\delta^2\bigl(I C_*(I)+O(I A_0+\delta^4 I^{11/2})\bigr).
\end{equation}
Thus $|\Delta I|\le C\delta^2(B_0+I A_0)$. By \eqref{eq:Cv} the
Lipschitz constant of $B_0$ as a function of $I$ tends to zero with
the neighbourhood and $|v|$. This gives the second inequality of
\eqref{eq:comparison}. For the first, we use
$B_1=(\beta+o(1))(Z-\psi(I))$ and $|\Delta\psi|\le C|\Delta I|$.
The latter estimate contributes a term $O(\delta^2 I A_0)$, which
we absorb into the term proportional to $\delta^2 A_0$ for small
$I$. We can now apply \eqref{eq:comparison} again to obtain
\eqref{eq:slaved}.

\bhead{Step 3. Incoming and outgoing increments}
Since $I>0$, we may divide \eqref{eq:Idiff} by $\delta^2 I$ to get
\begin{equation}\label{eq:radialrelative}
 \frac{\Delta I}{\delta^2 I}
   =C_*(I)+O\bigl(I|C_*(I)|+\delta^4 I^{9/2}\bigr).
\end{equation}
At a point with $I=s$ we must compare this estimate with the one
for the incoming step, which starts at $I_-$. The relative increment
bound gives $I_-\asymp s$, and
\[
 |C_*(I_-)-C_*(s)|
 \le C|I_--s|\le C'\delta^2 s(|C_*(I_-)|+\delta^4s^{9/2}).
\]
By the triangle inequality we can absorb the term involving
$|C_*(I_-)|$. The same estimate with $s$ in place of $I$ thus
holds for both normalized increments. At either extremum one
increment is nonnegative and the other nonpositive. Bounding
$C_*(s)$ from both sides and absorbing the error proportional to
$s|C_*(s)|$ proves \eqref{eq:extrema}.
\end{proof}

\bhead{Completion of the proof of Theorem~\ref{thm:main}}
For $L\ne0$, $\partial_I C_*$ has the sign of $L$ and is bounded
away from zero in a small neighbourhood by \eqref{eq:reduced}.
If $\rho L v\ge0$, then $|C_*(s,v,\delta)|\ge c_3 s$ by
\eqref{eq:Cv}, contrary to \eqref{eq:extrema} since $s>0$.

Suppose now that $\rho L v<0$. Comparing each extremum with the
root $s_*$ of \eqref{eq:s-bound}, we obtain
$|s-s_*|\le C\delta^4 s^{9/2}$ from \eqref{eq:extrema}.
Both extrema are therefore comparable to $s_*$. Since every value
of $I$ lies between them, we have on the entire section
\[
 |I-s_*|+|Z-Z_*|=O(\delta^4 s_*^{9/2})
\]
by \eqref{eq:slaved} and smoothness of $C_*,\psi$. Thus the entire
section lies in \eqref{eq:thick}. Every orbit in it stays in that
box in both time directions. By Lemma~\ref{lem:graph} the section
is contained in the constructed circle. It is closed by compactness
and open in the circle as a one-dimensional submanifold without
boundary. Since it is nonempty, it equals the circle.

Starting in the scaled variables $(R,Y,Z)$ of \eqref{eq:scales},
the changes leading to \eqref{eq:eqmap} and their inverses have
uniformly bounded derivatives and fix the origin.
Consequently a fixed small $r_0$ in \eqref{eq:countbox} suffices
for Lemma~\ref{lem:extrema}. Conversely, since $s_*=O(|v|)$ when
$L\ne0$, decreasing $c$ in \eqref{eq:wedge} places the constructed
circle inside \eqref{eq:countbox}. Its suspension lies in the flow
tube by smooth dependence over one turn.

\subsection{Cancellation of two nonzero cubic contributions}\label{sec:cancel}
Suppose that $L=0$ but $\gamma\ne0$. The two contributions in
\eqref{eq:L} cancel at first order in $I$. From the same layer data
we can compute the next coefficient in the oval average. Write
\begin{equation}\label{eq:fifth}
 D_5=-\frac{5\gamma}{18a^2}.
\end{equation}
This is the coefficient of $I^2$ in $C_*(I,0,0)$, in the scaling of
\eqref{eq:base}. In the next proposition we choose new constants
$c,r_0>0$, independent of $\eps$. We use $c$ for the parameter
interval and $r_0$ for the entire section in \eqref{eq:countbox}.

\begin{proposition}\label{prop:cancel}
Suppose that $a>0$, $L=0$ and $\gamma\ne0$ at a simple type II
crossing. For all sufficiently small $\eps>0$, the original flow
has an invariant $C^2$ two-torus throughout
\begin{equation}\label{eq:outer}
 0<|\mu-\mub|<c\eps,\qquad \rho D_5(\mu-\mub)<0 ,
\end{equation}
with normal signs given by $(D_5,\beta)$, a negative sign meaning
contraction. In the sense of \eqref{eq:countbox} this torus is unique.
Write $\sigma=\operatorname{sgn}D_5$ and $\tau=|\ell(\eps)|$.

If $\sigma\ell\ge0$, this torus shrinks to the periodic orbit at the
crossing. There is no torus in the same box at $\mub$ or for
$|\mu-\mub|<c\eps$ on the other side. If $\ell=0$, the first nonzero
radial term on the centre manifold is quintic.

If $\sigma\ell<0$, the torus extends across $\mub$ with nonzero section
radius. On the opposite side use
\begin{equation}\label{eq:double}
  \lambda_d=\frac{\sigma\rho(\mu-\mub)}{\eps\tau^2}>0,\qquad
  d_*=\frac1{|D_5|}.
\end{equation}
For any fixed $0<\alpha_d<d_*$ and all sufficiently small $\eps>0$
with this sign, the extended torus coexists with a smaller bifurcating
torus whenever $0<\lambda_d<d_*-\alpha_d$. There is no torus as in
\eqref{eq:countbox} for $\lambda_d>d_*+\alpha_d$ and
$|\mu-\mub|<c\eps$.
\end{proposition}

\begin{proof}
We compute the next coefficient and use it to find the possible
squared radii for the equivariant map. We then construct circles
for the exact map. Finally we apply Lemma~\ref{lem:extrema} to
arbitrary tori to obtain uniqueness and exclusion bounds.

\bhead{Step 1. The next moment}
Write $M_j=\av{R^j}$ and $E_j=\av{ER^j}$ for the averages in
Lemma~\ref{lem:means}. By \eqref{eq:means},
$\psi(I,0,0)=-\eta M_2/\beta$. Since $e\eta/\beta=\gamma/2$,
\begin{equation}\label{eq:momentdiff}
 I C_*(I,0,0)=\frac{\gamma}{6a}
           \left(E_4-\tfrac32 E_2 M_2\right).
\end{equation}
We use $u=R/\sqrt a$, $b=2\sqrt{I/a}$ and $\theta=\arg w$
from Section~\ref{sec:suspension}. The quadratic part of $u$ is
homogeneous of degree two in $w,\bar w$, so it contains no first
harmonic. Thus the coefficient of $b^2$ in $u$ is exactly
$\sin(2\theta)/6$. At the next order we obtain
$u_3''+u_3=\cos(3\theta)/4$. Hence
\[
 u=b\cos\theta+\frac{b^2}{6}\sin(2\theta)+
 b^3\left(c_1\cos\theta+c_2\sin\theta-\frac{\cos(3\theta)}{32}\right)
 +O(b^4).
\]
Averaging the second and fourth powers and using evenness in $b$ gives
\begin{align*}
 M_2/a&=b^2/2+(1/72+c_1)b^4+O(b^6),\\
 M_4/a^2&=3b^4/8+(5/192+3c_1/2)b^6+O(b^8).
\end{align*}
In the difference $M_4-3M_2^2/2$ the unknown harmonics do not
contribute at this order. We obtain $I^3/(3a)+O(I^4)$ independently
of $c_1,c_2$.

To recover the weight $E$, we average the derivative of $R^{j+1}$
to get $\av{R^jY}=-M_{j+2}/2$. From the first harmonics in
\eqref{eq:w} we also have $\av{R^2Y^2}=2aI^2+O(I^3)$,
$\av{R^4Y^2}=4aI^3+O(I^4)$ and $M_6=20I^3+O(I^4)$.
Expanding $E=\exp(Y/a)$ gives
\[
 E_2=M_2-2I^2/a+O(I^3),\qquad
 E_4=M_4-8I^3/a+O(I^4).
\]
Substitution into \eqref{eq:momentdiff} gives
$C_*(I,0,0)=D_5 I^2+O(I^3)$.

Suppose in addition that $\ell(\eps)=0$. Then
$\partial_I C_*(0,0,\delta)=0$ by \eqref{eq:exactL}. At $v=0$,
$I$ changes by $O(I^3)$ on $Z=\psi(I,0,\delta)$. This graph
therefore satisfies the centre manifold equation through degree
four in $w,\bar w$. As in \eqref{eq:cm}, the Taylor coefficients
through that degree are unique since $|\lambda_3|\ne1$. In the
radius $|w|$ the quintic coefficient is consequently
$\delta^2(D_5+O(\delta))/2$, which is nonzero.

\bhead{Step 2. Positive squared radii}
Put $\sigma=\operatorname{sgn}D_5$ and
$W_*(s,\delta)=-\sigma\rho V_*(s,\delta)$ with $V_*$ from
\eqref{eq:radius}. By Step~1 and implicit differentiation,
\begin{equation}\label{eq:bend}
 W_*(s,\delta)=b_\delta\sigma\ell s+s^2 H(s,\delta),\qquad
 b_\delta=\frac{2\rho |\kappa(\delta)|^2}{\partial_v C_*(0,0,\delta)}
 \longrightarrow2,\quad H(0,0)=|D_5|.
\end{equation}
Since $H$ is smooth and $\partial_s^2 W_*(0,0)=2|D_5|>0$,
$W_*(\cdot,\delta)$ is strictly convex on a fixed small interval
$0\le s\le s_0$. We have $W_*(0,\delta)=0$, and $W_*(s_0,\delta)$
is bounded away from zero on the positive side for small $\delta$
since $\ell\to0$. Thus for $0< -\sigma\rho v<c|\rho|$ with $c$
small, $W_*=-\sigma\rho v$ has exactly one positive solution
in this interval. At this solution
\[
 \partial_s W_*=W_*/s+s(H+s\partial_s H)\ge s|D_5|/2.
\]
If $\sigma\ell\ge0$, the solution tends to zero with $v$.
For $\sigma\ell<0$ we must also follow the solution across $v=0$.
Setting $\tau=|\ell|$ and $s=\tau t$, we obtain
\[
 \tau^{-2}W_*(\tau t,\delta)=-b_\delta t+t^2 H(\tau t,\delta).
\]
We set the right-hand side equal to $-\lambda_d$ on the side
of \eqref{eq:double}, including $\lambda_d=0$ for $v=0$.
The two limiting roots are
\[
   t_\pm=\frac{1\pm\sqrt{1-|D_5|\lambda_d}}{|D_5|}.
\]
For $0\le\lambda_d\le d_*-\alpha_d$ the roots are simple and
uniformly separated. Both persist for all small $\delta$. The
smaller root is zero at $\lambda_d=0$ and positive for $\lambda_d>0$.
At the corresponding squared radii $s_\pm$ the derivatives
$\partial_s W_*$ have signs $\pm$ and magnitudes at least
$c_4\tau$ for some $c_4>0$ depending on $\alpha_d$. The larger
root continues the solution from \eqref{eq:outer}.

\bhead{Step 3. The exact map}
At any positive root,
$\partial_I C_*=\sigma (\partial_v C_*/\rho)\partial_s W_*$.
The ratio $\partial_v C_*/\rho$ is positive. Thus $\partial_I C_*$
has sign $\sigma$ on the branch from \eqref{eq:outer} and its
larger-radius extension. At the smaller radius it has sign
$-\sigma$, the sign of $\ell$. On both branches its magnitude is
at least a fixed positive multiple of $s$ by Step~2, since
$s_\pm=O(\tau)$ in the coexistence region.

By \eqref{eq:normalmatrix} we may therefore take
$\nu=c'\delta^2s^2$ in the contraction and inverse contraction
bounds of Lemma~\ref{lem:graph}, for some fixed $c'>0$.
With $h_0=\delta^2s^2$, the bounds in \eqref{eq:errors} divided by
$\delta^2s^2$ are uniformly $O(\delta)$. Lemma~\ref{lem:graph}
gives a circle at each positive root. In the coexistence region
the squared radii differ by at least a constant times $\tau$, so
the two boxes are disjoint. Suspending the circles as in
Section~\ref{sec:suspension} gives the tori. At fixed $\eps$ the
smaller torus shrinks to the periodic orbit as $\lambda_d\downarrow0$.

\bhead{Step 4. Bounds for arbitrary tori}
Put $T_v=-\sigma\rho v$. At each extremum $s$ on a torus in
\eqref{eq:countbox}, Lemma~\ref{lem:extrema} and the lower bound on
$|\partial_v C_*|$ give
\begin{equation}\label{eq:Wbound}
     |W_*(s,\delta)-T_v|\le C\delta^4 s^{9/2}.
\end{equation}
For $T_v>0$ we divide by $s$. The derivative of
$(W_*(s,\delta)-T_v)/s$ is
$H+s\partial_sH+T_v/s^2\ge |D_5|/2$. Hence both extrema are within
$O(\delta^4 s^{7/2})$ of the positive root. By \eqref{eq:slaved} the
whole section lies in the corresponding box \eqref{eq:thick}, as in
Section~\ref{sec:count}. This proves uniqueness.

For $\sigma\ell\ge0$ and $T_v\le0$ we have
$W_*-T_v\ge s^2|D_5|/2$, contradicting \eqref{eq:Wbound}.

For $\sigma\ell<0$ and $T_v<0$, \eqref{eq:Wbound} gives
$s^2|D_5|/2\le b_\delta\tau s+C\delta^4s^{9/2}$.
Absorbing the last term gives $s=O(\tau)$. We may thus divide
\eqref{eq:Wbound} by $\tau^2$ and write $t=s/\tau$ to obtain
\[
  \lambda_d=2t-|D_5|t^2+o(1)\le d_*+o(1)
\]
uniformly as $\delta\to0$. This proves the upper exclusion.
\end{proof}

These bounds locate the end of the local coexistence interval to leading
order. They leave open the dynamics when $\lambda_d=d_*+o(1)$,
including the nature of the loss of the tori.

\section{Which averaged Hopf bifurcations predict tori?}\label{sec:transfer}

When $a>0$, we can evaluate $L$ in \eqref{eq:L} entirely on the
surface of fast cycles. How much agreement on this surface is
enough for an averaged flow to predict the bifurcation? We first
give conditions for agreement of the limiting cubics. When $L=0$
we compare higher Taylor coefficients of the two maps.

\subsection{Matching on the cycle surface}
Work in the coordinates of \eqref{eq:surface}. Consider a smooth
averaged flow
\begin{equation}\label{eq:avflow}
 \dot x=\mathcal F,\qquad
 (\dot y,\dot z)=\eps(\mathcal G,\mathcal H)
\end{equation}
depending on $(x,y,z,\mu,\eps)$. Suppose that at $\eps=0$, on
$y=m(x,z,\mu)$,
\begin{equation}\label{eq:compat}
 \mathcal F=0,\quad T\mathcal F_x=x,\quad
 T(\mathcal G,\mathcal H)=(U,V).
\end{equation}
For averages per unit time, $T$ is the physical period of the cycle.
For equations per turn, $T=1$. We may change the clock by a positive
factor common to all components. In \eqref{eq:compat} we take the
radial derivative at fixed slow variables.

Such flows exist locally. For example, we can set
\[
 T\mathcal F=\frac{x}{m_x}(m-y),\qquad
 T(\mathcal G,\mathcal H)=(U,V)
\]
with the cycle functions extended independently of $y$. The quotient
$x/m_x$ is smooth and nonzero at the fold by \eqref{eq:surface}.

\begin{corollary}\label{cor:average}
At a simple type II crossing with $a>0$, every flow
\eqref{eq:avflow} satisfying \eqref{eq:compat} has a transverse Hopf
spectral crossing at $\mu=O(\eps)$. In time units of one turn its
real Hopf cubic, with the eigenvector normalized as in
Theorem~\ref{thm:main}, tends to $L$. If $L\ne0$, the averaged Hopf
and the original torus bifurcation are both nondegenerate and have the
same side relative to their own critical parameters.
\end{corollary}

\begin{proof}
We multiply \eqref{eq:avflow} by a positive smooth extension of $T$.
The time-one map then satisfies \eqref{eq:P} and \eqref{eq:matching}.
We first check that its nearby fixed points are equilibria. For a
vector field $A$ with flow $\varphi^t$, the time-one displacement
is $(\int_0^1 D\varphi^t(u)\,\dd t)A(u)$. At the reference point
the linearization of our vector field is nilpotent, so the integral
matrix is unipotent there and remains invertible nearby.

Under the simple crossing assumptions, \eqref{eq:P} and
\eqref{eq:matching} suffice for the weak root \eqref{eq:weak},
the spectral crossing \eqref{eq:pair} and the cubic calculation
of Section~\ref{sec:avg}. Since the eigenvalues of the vector field
tend to zero, we recover them by taking logarithms of the multipliers
near one. For the cubic, integrating
$\dot w=\ii\omega w+c w|w|^2+O(|w|^4)$ for one time unit gives
$e^{\ii\omega}c$ as the coefficient in the map. Its real radial
coefficient is $\Rea c$. This proves the comparison in the stated
time units. A positive change of clock preserves the periodic orbits
and their side of bifurcation.
\end{proof}

We can compare the two contributions to $L$ with those in the
one-fast-variable normal form of \cite[(2.1)]{G}. In fast time it reads
\[
 \dot r=y-r^2,\qquad \dot y=\eps(z-r),\qquad
 \dot z=\eps(-\mu-a_0r-b_0y-c_0z).
\]
With $d_0=a_0+c_0\ne0$, use $x=-2r$, $\tilde y=-2y$,
$\tilde z=z-a_0y$ and $T=1$. On $y=r^2$ the coefficients in
\eqref{eq:drifts} are
\[
 (a,e,\beta,\rho)=(1,-2,-d_0,2/d_0),\qquad
 (\gamma,\eta)=\left(-\frac{a_0}{2},-\frac{b_0+a_0 d_0}{4}\right).
\]
Since $S_\eps(0,0)=-c_0$ for the time-one map,
\eqref{eq:shift} gives $\mub=-a_0d_0\eps/2+O(\eps^2)$.
Equation \eqref{eq:L} gives $L=a_0/4+b_0/(2d_0)$.
To compare coefficients we use the scaling of \cite[(2.2)]{G},
where $(A,B,C)=(\delta a_0,\delta^2 b_0,\delta c_0)$.
Since $x=-2r=w+\bar w$ to first order, the leading real amplitude
in $r$ is $|w|$. Dividing this amplitude by $\delta$ and multiplying
fast time by $\delta$ gives the leading radial coefficient
$\delta L=A/4+B/(2(A+C))$, in agreement with \cite[\S3.1]{G}.
The two contributions can already cancel in this normal form.

\subsection{Why a nonzero limiting cubic matters}
Even under \eqref{eq:compat} the averaged cubic can be nonzero for
every fixed $\eps>0$ while the exact return has a centre at the
crossing. We exhibit this difference by writing the same system
in two sets of coordinates.

\bhead{The original flow}
On the fast annulus of Section~\ref{sec:counter}, consider
\begin{equation}\label{eq:center}
 \dot\phi=1,\quad \dot r=y+r^2,\quad
 \dot y=\eps(-r+z),\quad \dot z=\eps(\mu-z).
\end{equation}
With $x=2r$ and normal slow coordinate $2y$ the normalized data
are $a=1$, $e=2$, $\beta=-1$, $\rho=2$ and $\gamma=\eta=0$.
The spectral crossing occurs at $\mu=0$. Every compact invariant
set lies in $z=\mu$. On this plane, direct differentiation shows
that the $(r,y)$ flow multiplies the area form
$e^{2y/\eps}\dd r\wedge\dd y$ by $e^{2\mu t}$ in time $t$.

Suppose that $\mu\ne0$ and there is a local invariant torus.
Its section at $\phi=0$ consists of finitely many disjoint circles
permuted by the time-one map. One of these circles returns to
itself after some $n\ge1$ turns. All its images for $0\le t\le n$
lie in a compact rectangle inside the coordinate strip.

To apply the area law to the interior, we extend the planar field
using a smooth cutoff supported compactly in the strip and equal
to one on this rectangle. The global flow of the extended field
maps the bounded Jordan interior onto the bounded interior of
each image. By convexity these interiors also lie in the rectangle,
so the area law holds throughout. At $t=n$ the interior returns to
itself, contradicting $e^{2\mu n}\ne1$.

For $\mu=0$, the function
\[
 e^{2y/\eps}(r^2+y-\eps/2)+\eps/2
\]
is a first integral with a strict nondegenerate minimum at zero.
Thus we have a centre, with tori at the critical parameter itself.

\bhead{The phase average}
We now use the slow variable $Y=y+\eps f_0(\phi)K(r)$, where
$f_0(\phi)=\sin(2\pi\phi)$ and $K(r)=r+r^2$. This change is the
identity on the section, so the exact return is unchanged. The
equations for the first two transverse variables become
\begin{align*}
 \dot r&=Y+r^2-\eps f_0 K,\\
 \dot Y&=\eps\bigl[-r+z+f_0' K+
                    f_0 K'(Y+r^2-\eps f_0 K)\bigr].
\end{align*}
Averaging these right-hand sides over $\phi$ at fixed $r,Y,z$ gives
\begin{equation}\label{eq:shadow}
 \dot r=Y+r^2,\qquad
 \dot Y=\eps[-(1+\sigma)r-3\sigma r^2-2\sigma r^3+z],
 \qquad \sigma=\eps/2 ,
\end{equation}
with the same $z$ equation. On $Y=-r^2$ the extra terms in the
unaveraged slow bracket at $\eps=0$ integrate to zero. Thus the
fast multiplier and drift agree as in \eqref{eq:compat} when we
use the log multiplier as radial coordinate.

For the averaged system \eqref{eq:shadow} we check the Hopf
conditions at $\mu=0$. The planar trace along the equilibrium
branch is $2r$, with
$\partial_\mu r=1/(1+\sigma)$ at the crossing, and
$\omega^2=\eps(1+\sigma)$. In the plane $(r,-Y/\omega)$ we can
use \eqref{eq:turn-cubic} with $k=3\eps\sigma/\omega$.
The additional cubic in the second component has zero radial mean
since $\av{\sin\theta\cos^3\theta}=0$ for uniform angle. Converting
the cubic for the planar radius from one revolution to unit time gives
\[
 \frac{\omega}{2\pi}\left(-\frac{2\pi k}{4\omega^2}\right)
 =-\frac{3\sigma}{4(1+\sigma)} .
\]
The Hopf bifurcation is therefore nondegenerate for each $\eps>0$.
This phase average agrees with the layer data, yet its order-$\eps$
cubic fails to describe the exact return.

\subsection{A finite-order comparison when the leading term vanishes}
To go beyond the limiting cubic we construct an averaged flow
directly from a Taylor polynomial of the original return. We use
a finite version of the logarithm for formal embedding at a unipotent
point \cite[\S3.2, Appendix B]{JK}. The main question is how many
orders of accuracy we lose when we invert the nearly singular
matrices in the formula for the cubic.

We use total Taylor degree in $(u,\mu,\eps)$ at zero. The extended
map fixes $\mu$ and $\eps$. In the next proposition we normalize
the eigenvector by its first component. The real Hopf cubic is the
real part of the continuous-time coefficient without division by
the frequency.

\begin{proposition}\label{prop:higher}
Let $a>0$ at a simple type II crossing and let $m\ge0$ be an integer.
Put $n=m+4$. From the $n$-jet of the original return one can construct
a polynomial flow of the form \eqref{eq:avflow} with time-one map
having the same $n$-jet. Any such flow with nilpotent linearization
at the reference equilibrium has a Hopf spectral crossing with
parameter $\widehat\mu$ and real cubic $\widehat\ell$ satisfying
\begin{equation}\label{eq:compare}
 \widehat\mu-\mub=O(\eps^{m+3}),\qquad
 \widehat\ell-\ell=O(\eps^{m+1}).
\end{equation}
A first nonzero coefficient at degree $m$ in $\widehat\ell$
therefore suffices for a nondegenerate torus bifurcation for every
sufficiently small positive $\eps$, with invariant tori on a
one-sided interval of length $c_m\eps^{2m+1}$, $c_m>0$.
For real analytic
\eqref{eq:system}, existence of such a finite $m$ is also necessary
for this nondegenerate conclusion on the one-turn branch.
\end{proposition}

\begin{proof}
We give the construction, compare the critical points and estimate
the cubic. The last step treats the analytic case.

\bhead{Step 1. A logarithm of the Taylor polynomial}
Let $U_0$ be pullback by the extended return on the algebra of
polynomials truncated after degree $n$. The linear part of
the extended return is unipotent by \eqref{eq:DK} and the fact
that the parameter coordinates are fixed. Pullback preserves the filtration by degree.
Triangularizing on each homogeneous quotient shows that $U_0$
is also unipotent. Thus the sum
\[
 U_0^t=\sum_{k\ge0}\binom{t}{k}(U_0-\Id)^k
\]
is a finite polynomial in $t$. For nonnegative integers $t$ it is
multiplicative. By polynomial identity the same holds for every $t$.
Differentiating the product rule for $U_0^t$ at $t=0$, we obtain
a derivation $\log U_0$ that vanishes on both parameters.

On $y,z$ this derivation has a factor $\eps$. Indeed $U_0-\Id$
maps these coordinates into the ideal $(\eps)$ and preserves that
ideal. The polynomial representatives of the derivation on $x,y,z$
therefore define a vector field of the required form. Its linear
part is nilpotent. Exponentiating the derivation on the truncated
algebra gives $U_0$ at time one, proving agreement through degree $n$.

\bhead{Step 2. Critical points}
We use hats for the second map. Its displacement agrees with the
original displacement through degree $n$. Dividing the two slow
components by $\eps$ in \eqref{eq:P} loses one order, so
$\widehat K-K$ vanishes to total order at least $n$. In particular
\eqref{eq:DK}, the simple weak root and the transverse derivative
$\rho$ are unchanged.

We solve $K=0$ and $\Psi=0$ together for $(u,\mu)$. Off the branch
we define $b$ and $\Psi$ by the same determinant formulas
\eqref{eq:weak} and \eqref{eq:pair}. The system is regular at zero
because the Schur complement after solving $K=0$ is $\rho$.
Only derivatives of $K$ through order one enter these equations.
At the original crossing, which is $O(\eps)$, the hatted equations
therefore have residual $O(\eps^{n-1})$. By the implicit function
theorem the two crossing points, including their parameters,
differ by $O(\eps^{n-1})$.

As in Corollary~\ref{cor:average}, nilpotence at the reference point
implies that $\int_0^1D\varphi^t\,\dd t$ is invertible for the hatted
flow. Its fixed point is thus an equilibrium, and logarithms near
one give a Hopf spectral crossing. At the respective crossing points
the spatial derivatives of order $k=1,2,3$ of the two functions $K$
differ by $O(\eps^{n-k})$.

\bhead{Step 3. Precision of the cubic}
For $\delta=\sqrt\eps>0$, let $J,B_2,B_3$ be the first three derivatives
of $(Q-\Id)/\delta$ at the critical fixed point in \eqref{eq:scales},
before the change \eqref{eq:w}. They are bounded. Their hatted
counterparts differ by
\begin{equation}\label{eq:jetloss}
 O(\delta^{2n-k-2})\quad (k=1,2,3),
\end{equation}
since the input scaling contributes $O(\delta^k)$ and the largest
output factor on $K$ is $\delta^{-2}$.

The limiting eigenvalues $0,\pm\ii\sqrt a$ of $J$ are simple.
Write $\lambda=1+\delta\xi$ for the upper critical multiplier.
For the eigenvalue $\xi$ of $J$ choose a right vector $q_0$ with
first entry one and a left row $p_0$ with $p_0 q_0=1$. By simplicity
the changes in $\xi,p_0,q_0$ are all $O(\delta^{2n-3})$. Set
\[
 T_2=((2\xi+\delta\xi^2)\Id-J)^{-1}.
\]
The multidimensional map formula \cite[First Lyapunov coefficient]{KS}
in this scaling is
\begin{equation}\label{eq:direct}
 \begin{aligned}
 \ell=\frac{1}{2\delta}\Rea\Bigl(\bar\lambda p_0\bigl[&
 B_3(q_0,q_0,\bar q_0)-2B_2(q_0,J^{-1}B_2(q_0,\bar q_0))\\
 &+B_2(\bar q_0,T_2 B_2(q_0,q_0))\bigr]\Bigr).
 \end{aligned}
\end{equation}
The prefactor accounts for three scalings. Each second or third
derivative of $Q$ contributes a factor $\delta$. The inverses for the constant and
second harmonics are $-J^{-1}/\delta$ and $T_2/\delta$, respectively.
Returning to the original eigenvector normalization contributes
$\delta^{-2}$.

The matrix $T_2$ stays bounded. The weak eigenvalue
of $J$ is $\delta b$, so $J^{-1}=O(\delta^{-1})$. In the resolvent
identity for the difference of the inverses we have two such factors
and a difference of order $\delta^{2n-3}$ by \eqref{eq:jetloss}.
Hence the inverse difference is $O(\delta^{2n-5})$. Each term
inside the real part in \eqref{eq:direct} changes by at most this
order. Including the prefactor, the error in $\ell$ is
$O(\delta^{2n-6})=O(\eps^{m+1})$. For the hatted flow the resonant
cubic $c$ again gives $e^{\ii\omega}c$ at time one, so the real
coefficient is $\Rea c$ as in Corollary~\ref{cor:average}.

By \eqref{eq:exactL} the real cubic is smooth and even in $\delta$.
Thus \eqref{eq:compare} preserves its coefficients through degree $m$
in $\eps$. If the first nonzero coefficient has degree $m$, then
$|\ell|\asymp\eps^m$ for all sufficiently small $\eps>0$. The
spectral conditions follow from \eqref{eq:shift}--\eqref{eq:spec}.
The interval in Proposition~\ref{prop:small-cubic} has length
comparable to $\eps|\ell|^2\asymp\eps^{2m+1}$, and we suspend the
circles as in Section~\ref{sec:suspension}.

\bhead{Step 4. Analytic necessity}
For analytic \eqref{eq:system} we first use an analytic section
and choose analytic slow coordinates by the implicit function
theorem. We extend $x$ by $\log(1+D_r)$ as in
Section~\ref{sec:continuation}. The return, the fixed point branch
and the critical parameter are then analytic. Since the divided
spectral roots are simple, \eqref{eq:direct} is real meromorphic
in signed $\delta$ near zero. The possible pole is removable by
boundedness. By evenness the coefficient is analytic in $\eps$.
Unless $\ell$ vanishes identically, it has a first nonzero term
at a finite order, which we detect by \eqref{eq:compare}.

It remains to see why the test is independent of the admissible
smooth chart or section. Let $H$ conjugate the two returns, including
phase transport if needed. In unscaled coordinates the normalized
eigenvector is $q=\diag(1,\delta,\delta)q_0$. Its image at the
critical point has first component $h=DH_1\,q$. We can transport
the whole normal form by $H$ before renormalizing. The new complex
amplitude is then $hw$ to first order, so the real cubic is
multiplied by $|h|^{-2}$.

As $\delta\to0$, $q\to(1,0,0)^T$, the tangent to the cycle surface
at fixed $z$ by \eqref{eq:surface}. Phase transport preserves $x$
on the surface, so $h\to1$. Changing the sign of $\delta$ conjugates
$q$. Hence $|h|^{-2}$ is smooth and even near zero and preserves
both the first nonzero order and identical vanishing.
\end{proof}

For $m\ge2$ the error bound for the critical parameter in
\eqref{eq:compare} need not be smaller than the guaranteed interval
of existence. To obtain $\widehat\mu-\mub=o(\eps^{2m+1})$, we can
repeat the comparison with degree $n=\max(m+4,2m+3)$. Then
$\widehat\mu-\mub=O(\eps^{n-1})=o(\eps^{2m+1})$.

\subsection{The smooth boundary of the test}
No test using the entire Taylor series at $\eps=0$ can decide all
smooth cases. Add $b(\eps)r^3$ to $\dot r$ in \eqref{eq:center}, with
$b$ flat at zero. The crossing stays at $\mu=0$. For $b=0$ the centre
has zero real cubic. In polar coordinates on $(r,-y/\sqrt\eps)$
the added term contributes $b(\eps)\av{\cos^4\theta}=3b(\eps)/8$
to the cubic in the real radius per unit time. For the time-one map the
normalizations $r=w+\bar w$ to first order and $x=2r$ give, respectively,
\[
  \ell_r=4\cdot\frac{3b(\eps)}8=\frac{3b(\eps)}2,\qquad
  \ell=\ell_r/4=\frac{3b(\eps)}8 .
\]
The three choices $b=0$, $b=\exp(-1/\eps^2)$ and
$b=\exp(-1/\eps^2)\sin(1/\eps)$ have identical jets. For $b=0$
there are no nondegenerate crossings. The second choice gives a
nondegenerate crossing for every small $\eps>0$, while the third
gives degeneracies accumulating at zero. In the second case
\eqref{eq:small-wedge} still guarantees an interval of positive
length at each small $\eps>0$, though the guaranteed length is
smaller than every power of $\eps$.

\section{A polynomial oscillator with two feedback variables}\label{sec:example}

In this example both slow variables influence the fast oscillation,
although all fast cycles at $\eps=0$ are circles. In a quintic
oscillator we let $y$ control the gain and $z$ the frequency. Each
slow equation in turn measures a different Cartesian component of
the fast point, and the slow variables interact directly.

Let $J(X_1,X_2)=(-X_2,X_1)$, $r=|X|^2-1$ and $\omega=2\pi$.
In physical time our system is
\begin{equation}\label{eq:model}
 \begin{aligned}
 \dot X&=\tfrac12(y-r^2)X+\omega(1+r+z)JX,\\
 \dot y&=\eps(-r-2y+z+X_1),\\
 \dot z&=\eps(\mu-z+y+X_2).
 \end{aligned}
\end{equation}
The terms $X_1,X_2$ break rotational symmetry. They average to zero
on every layer cycle, yet they change the first-order shift.

\subsection{Test on the family of circles}
With $\phi$ measured in turns, we have $\dot r=(1+r)(y-r^2)$
and $\dot\phi=1+r+z$. Near $r=y=z=0$ the cycles $y=r^2$ have
period $(1+r+z)^{-1}$. They attract for $r>0$ and repel for $r<0$.
At $r=y=z=0$ the return in phase time has $D_y=1$ and $D_{rr}=-2$,
verifying \eqref{eq:fold}. These cycles are separated from the fast
equilibrium at $X=0$.

Using $-2y$ and $z$ as slow coordinates in \eqref{eq:surface}, we
obtain the log multiplier and integrated drifts
\begin{equation}\label{eq:model-data}
 x=-\frac{2r(1+r)}{1+r+z},\qquad
 U=\frac{-2(-r-2r^2+z)}{1+r+z},\qquad
 V=\frac{\mu-z+r^2}{1+r+z}.
\end{equation}
At $z=0$, $x=-2r$ and $-2y=-x^2/2$ on the family. In particular
$V_x(0)=0$ and
\[
 \begin{gathered}
 (a,e,\beta,p,q)=(1,-2,-1,0,1),\qquad (\gamma,\eta)=(1/2,1/4),\\
 \rho=-2,\qquad L=-1/4 .
 \end{gathered}
\]
At fixed weak coordinate the contribution $\gamma/(2a)$ is $+1/4$.
The response of the weak coordinate reverses the sign of the cubic.

\subsection{Parameter shift from one turn}
We return to the physical variables $r,y,z$ and set $\mu=\eps m$
with $m$ bounded. Let $C=\cos(\omega\phi)$ and $S_1=\sin(\omega\phi)$.
Dividing by $\dot\phi$ gives the exact equations for one turn,
\begin{equation}\label{eq:phase}
 \begin{aligned}
 r'&=\frac{(1+r)(y-r^2)}{1+r+z},\\
 y'&=\eps\frac{-r-2y+z+\sqrt{1+r}\,C}{1+r+z},\\
 z'&=\eps\frac{\eps m-z+y+\sqrt{1+r}\,S_1}{1+r+z}.
 \end{aligned}
\end{equation}
By Theorem~\ref{thm:main} and Section~\ref{sec:continuation}
the one-turn branch is smooth. Along it we write
$(r,y,z)=\eps(R,Y,Z)+O(\eps^2)$. At first order
$R'=Y$, $Y'=C$ and $Z'=S_1$. Periodicity of $R$ requires $Y$ to
have zero mean. Thus
\begin{equation}\label{eq:harmonics}
 Y=S_1/\omega,\qquad Z=z_0-C/\omega,\qquad
 R=r_0-C/\omega^2 .
\end{equation}
To determine $r_0,z_0$ we integrate the slow equations at the
next order. With brackets denoting the mean over $0\le\phi\le1$,
periodicity requires
\begin{equation*}\tag{8.4a}\label{eq:slowmeans}
\begin{aligned}
 0&=-r_0+z_0+\av{(-R/2-Z)C}
      =-r_0+z_0+\frac{1}{4\omega^2}+\frac{1}{2\omega},\\
 0&=m-z_0+\av{(-R/2-Z)S_1}=m-z_0 .
\end{aligned}
\end{equation*}
We integrate the spatial divergence in \eqref{eq:phase} to obtain
the log determinant of the phase return. The three contributions
at order $\eps$ are $-2R$, $-2$ and $-1-S_1$. Hence
\[
 S(\eps m,\eps)=\eps(-2r_0-3)+O(\eps^2).
\]
At the crossing this equals $\log\lambda_3=-\eps+O(\eps^2)$,
so $r_0=-1$ to leading order. Substituting $z_0=m$ into the first
mean equation gives
\begin{equation}\label{eq:model-result}
 \boxed{\displaystyle
 \mub(\eps)=-\left(1+\frac1{4\pi}+\frac1{16\pi^2}\right)\eps
                 +O(\eps^2).}
\end{equation}
By Theorem~\ref{thm:main} an attracting torus exists throughout
$\mub(\eps)-c\eps<\mu<\mub(\eps)$ for all small $\eps>0$.

Uniform phase averaging at fixed $(r,y,z)$ removes $X_1,X_2$ from
the slow equations of \eqref{eq:model} and preserves \eqref{eq:model-data}.
Without the harmonics in \eqref{eq:harmonics} we obtain $r_0=m$
and a Hopf bifurcation at $-\eps+O(\eps^2)$. Thus the layer
integrals and the limiting cubic alone do not determine the
first-order shift.

\subsection{Comparison with direct shooting}
Figure~\ref{fig:osc} compares the analytic limits with computations
from \eqref{eq:phase} for $\eps=0.04/4^j$, $0\le j\le5$. We solved
the three periodicity conditions together with the unit-modulus
condition by integrating the first variational equation over one
turn. For the cubic we also integrated the second and third
variational equations.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.88\linewidth]{figures/oscillator.pdf}
\caption{Computed deviations $|\mub/\eps-\mu_1|$ and $|\ell+1/4|$
at finite $\eps$ from the analytic limits for \eqref{eq:model},
with $\mu_1$ from \eqref{eq:model-result}.}\label{fig:osc}
\end{figure}

Following \cite[First Lyapunov coefficient]{KS}, we computed
$\ell_r$ from the unscaled return derivatives in $(r,y,z)$ with
the right eigenvector $q$ normalized by $q_r=1$. Equation
\eqref{eq:direct} is the scaled version of this formula. We extended
$x$ in \eqref{eq:model-data} independently of $y$ and used
$\ell=\ell_r/|\dd x(q)|^2$ to compute the deviation from the
limiting cubic.

As a check on the floating-point computation with DOP853, we
decreased the relative tolerance from $8\cdot10^{-13}$ to
$8\cdot10^{-14}$, keeping the absolute tolerance one hundredth
as large. Each plotted quantity changed by less than $2\cdot10^{-11}$.

\subsection{Opposite criticalities with the same layer data}\label{sec:feedback}
To balance the two contributions in \eqref{eq:L}, we replace
$-2y$ by $-3y$ in the slow equation of \eqref{eq:model}.
We also replace $y-r^2$ in the fast equation by
$y-r^2+\eps b r^3$ with $b\in\R$. Only the first change affects
the layer data. In \eqref{eq:model-data} the coefficient of $r^2$
inside the parentheses in $U$ is now $-3$. Thus $\gamma=1$,
$\eta=1/4$, $L=0$ and $D_5=-5/18$, while $\rho=-2$ and $\beta=-1$
as before.

Write $h=1/(2\pi)$. The mean conditions \eqref{eq:slowmeans}
for $r_0,z_0$ are unchanged, since replacing $-2y$ by $-3y$
adds $-\av{Y}=0$ to the first one. The log
determinant is now $\eps(-2r_0-4)+O(\eps^2)$, so that $r_0=-3/2$
at leading order. The critical parameter and cubic satisfy
\begin{equation}\label{eq:feedback}
 \begin{aligned}
 \mub&=-\left(\frac32+\frac h2+\frac{h^2}4\right)\eps+O(\eps^2),\\
 \ell&=\frac{2h^4-5h^3+3h^2+2h-6+3b}{8}\,\eps+O(\eps^2).
 \end{aligned}
\end{equation}
We compute the cubic in Appendix~\ref{sec:feedback-proof} using
the periodic terms through fourth order in $\sqrt\eps$.

Since $0<h<1/6$, the coefficient of $\eps$ in $\ell$ is negative
for $b=0$ and positive for $b=4$. Thus both families have
nondegenerate torus bifurcations for every sufficiently small
$\eps>0$, with different criticalities.

For $b=0$ an attracting torus bifurcates on the side $\mu<\mub$
and exists throughout $\mub-c\eps<\mu<\mub$ by
Proposition~\ref{prop:cancel}.

For $b=4$, let $\mub=\mub(\eps,4)$ be the exact critical value.
An attracting torus exists for $\mub-c\eps<\mu<\mub$ and persists
across $\mub$. A saddle torus bifurcates on the side $\mu>\mub$.
Let $l_4=(2h^4-5h^3+3h^2+2h+6)/8$.
For each fixed $0<\xi<9l_4^2/5$ and all sufficiently small $\eps>0$
the two tori coexist throughout
\[
          0<\mu-\mub<(9l_4^2/5-\xi)\eps^3 .
\]
There is no torus in the sense of \eqref{eq:countbox} for
$(9l_4^2/5+\xi)\eps^3<\mu-\mub<c\eps$. Indeed, in
\eqref{eq:double} we have $d_*=18/5$ and
$\lambda_d=2(\mu-\mub)/(\eps^3(l_4+O(\eps))^2)$.

Finally we can choose $b$ smoothly so that $\ell=0$ exactly.
The calculation is smooth jointly in $b$ and signed $\delta$.
By evenness, $\ell/\eps$ extends smoothly to $\eps=0$ with
$b$ derivative $3/8$. The implicit function theorem therefore
gives $b=b_*(\eps)=(6-2h-3h^2+5h^3-2h^4)/3+O(\eps)$.
For this choice Proposition~\ref{prop:cancel} gives a quintic
bifurcation with an attracting torus on the side $\mu<\mub$.

\section{A calcium oscillator with a fold of noncircular cycles}\label{sec:ph}

For the polynomial oscillator we knew the fast cycles explicitly.
In the Politi--H\"ofer system of \cite[\S4 and Appendix~A]{Vo} we
must first locate the reference cycle. We use interval bounds to
verify the hypotheses at $\eps=0$, then apply Theorem~\ref{thm:main}
to the four-dimensional flow for sufficiently small $\eps>0$.

\subsection{Parameters and bifurcation}
Write $C=c_t$, $\nu=V_{\rm PLC}$ and $K=K_{3K}$. In the physical
time of \cite[(4.4)]{Vo}, set $d_0=0.25\cdot5.405$ and
$d_1=0.1d_0/(0.472938\cdot0.01)$. We use the following local
notation for the fluxes,
\begin{equation}\label{eq:ph-flux}
 \begin{aligned}
 F&=\left[7.4\left(\frac{rc}{0.2+c}\frac{p}{0.13+p}\right)^3
       +0.00148\right](5.405C-6.405c)-\frac{0.25c^2}{0.01+c^2},\\
 J&=\frac{1-r(1+c/0.3)}{6.6},\\
 A&=d_0\left(0.1+4.5\nu-\frac{c^2}{0.0144+c^2}\right),\qquad
 B=d_1\left(\nu-\frac{pc^2}{K^2+c^2}\right).
 \end{aligned}
\end{equation}
With all decimals interpreted as exact, the family is
\begin{equation}\label{eq:ph}
 \dot c=F+\eps A,\qquad \dot r=J,\qquad
 \dot C=\eps A,\qquad \dot p=\eps B.
\end{equation}
Here $\eps$ is the small parameter of \cite[(4.5)]{Vo}.
With $Q_c=1$ in the units of \cite[Appendix~A, Table~2]{Vo},
we fix the dimensionless rate at
\[
 \widehat k_{3K}=\frac{k_{3K}Q_c}{\delta_{\rm V}V_{\rm pm}}
     =\frac{0.1}{0.472938\cdot0.01}=\frac{d_1}{d_0},
\]
where $\delta_{\rm V}$ is Vo's membrane flux parameter.
As $\eps$ varies in \eqref{eq:ph}, both tabulated slow fluxes
in \cite[(4.4)]{Vo} acquire the factor $\eps d_0/(0.472938\cdot0.01)$.
The same factor applies to the slow flux in the $c$ equation.
We compare the tabulated $K=0.4$ with $K=0.05$, changing only this
concentration constant.

In both cases we use the ascending section $c=0.2$.
Appendix~\ref{sec:verify} gives the smaller boxes in which we
isolate the roots reported in \eqref{eq:ph-roots}.

\begin{proposition}\label{prop:ph}
For each indicated $K$, system \eqref{eq:ph} has a simple type II
crossing with the following initial receptor fraction $r_0$, slow
coordinates, minimal layer period and parameter, each within $10^{-8}$
of the entry shown,
\begin{equation}\label{eq:ph-roots}
\begin{array}{c|rrrrr}
 K&r_0&C&p&T&\nu_0\\ \hline
 0.4&0.78959629&0.67969731&0.51504996&22.56892558&0.09263936\\
 0.05&0.71194058&2.32134909&0.14739077&19.14640983&0.12901068
\end{array}
\end{equation}
For every sufficiently small $\eps>0$ the original system has a
nondegenerate torus bifurcation at
$\nu_*(\eps)=\nu_0+\nu_1\eps+O(\eps^2)$, where
\begin{equation}\label{eq:ph-shift}
 \begin{aligned}
 12.45196&<\nu_1<12.45197 &&(K=0.4),\\
  6.31802&<\nu_1<6.31803 &&(K=0.05).
 \end{aligned}
\end{equation}
For some $c_0>0$ an attracting two-torus exists throughout
$0<\nu-\nu_*(\eps)<c_0\eps$.
\end{proposition}

For $K=0.05$ the value of $\nu_0$ in \eqref{eq:ph-roots} rounds to
$0.129011$, the limiting value of $V_{\rm PLC}$ reported for the
numerical continuation of TR3 in \cite[\S6.3, Fig.~13]{Vo}.
This rounded agreement leaves open which $K$ was used in that
continuation. Both calculations are local. They neither exclude
other folds nor continue the tori to a prescribed positive $\eps$.

\subsection{Derivatives from periodic boundary conditions}
We can evaluate the criterion without parametrizing the cycles
by a radius. Write $u=(r_0,C,p,T)$, where $C,p$ are initial
values. Along the solution of \eqref{eq:ph} starting at
$(0.2,r_0,C,p)$ we compute
\begin{equation}\label{eq:shoot}
 \begin{aligned}
 f_b&=(c(T)-0.2,r(T)-r_0),\\
 \Lambda&=\int_0^T\bigl(F_c+J_r+\eps(A_c+B_p)\bigr)\,\dd t,
 & \mathcal I&=\int_0^T(A,B)\,\dd t,\\
 \mathcal Q(u,\nu,\eps)&=(f_b,\Lambda,\mathcal I).
 \end{aligned}
\end{equation}
At $\eps=0$ the two equations $f_b=0$ express periodicity.
On a layer cycle $\Lambda$ is $x$ in \eqref{eq:intrinsic}, and
$\mathcal I$ is the integrated slow drift in $(C,p)$. Neither
the cycle nor $\Lambda$ depends on $\nu$.

For $\eps>0$ we need both $f_b=0$ and $\mathcal I=0$ for periodicity.
On this branch $\Lambda$ equals $S$ in \eqref{eq:S} by the
four-dimensional identity \eqref{eq:div-four}.

\begin{proof}[Proof of Proposition~\ref{prop:ph}]
We derive the fold and drift tests from the first two derivatives
of \eqref{eq:shoot}, then use the enclosures of
Appendix~\ref{sec:verify}.

\bhead{Step 1. The fold}
All derivatives below are evaluated at the enclosed zeros of
$\mathcal Q(\cdot,\cdot,0)$, where $F>0$ at the return. Write
$D=D_u$, $\pi u=(C,p)$ and set
\begin{equation}\label{eq:ph-coords}
 M=D(f_b,\Lambda,p),\qquad
 b=M^{-1}e_3,\qquad t=M^{-1}e_4 ,
\end{equation}
where $e_i$ are standard basis vectors.
The verified invertibility of $M$ implies that $D f_b$ has rank
two. Since $F>0$ at the return, we can solve the first equation
for $T$. The second then gives the scalar displacement of
\eqref{eq:fold}, denoted here by $D_{\rm ret}$. Its $r_0$ derivative
vanishes because the return multiplier is $e^\Lambda=1$. Its full
gradient is nonzero by the rank condition. Hence at least one
slow derivative is nonzero.

Varying $r_0$ with $T$ determined by the first equation and the
slow coordinates fixed gives a nonzero vector in $\ker D f_b$.
Its $p$ component vanishes, so it is proportional to $b$ by
\eqref{eq:ph-coords}. Thus $\pi b=0$. On the cycle surface we have
$\Lambda=\log(1+\partial_{r_0}D_{\rm ret})$. Differentiating along
$b$ and using $D\Lambda\,b=1$, we obtain
$1=(\partial_{r_0}^2 D_{\rm ret})b_{r_0}$, proving the fold condition.

\bhead{Step 2. Adapted derivatives}
The projection of the fold has tangent $\pi t=(t_C,1)$.
Put
\begin{equation}\label{eq:ph-shear}
 N=(1,-t_C),\quad I_x=D\mathcal I\,b,\quad
 \zeta=\frac{(-(I_x)_2,(I_x)_1)}{N I_x}.
\end{equation}
The interval bounds verify $N I_x\ne0$. Thus $\zeta\pi t=1$
and $\zeta I_x=0$. We take $z$ to be the linear form $\zeta$
applied to the displacement from the reference slow point.
In the coordinates $(x,z)$ on the cycle family we now have
$u_x=b$ and $u_z=t$. For the second derivative we set
\begin{equation}\label{eq:ph-second}
 \begin{aligned}
 H&=D^2\mathcal Q[b,b]
   =\mathcal Q_{r_0r_0} b_{r_0}^2+
      2\mathcal Q_{r_0 T} b_{r_0} b_T+\mathcal Q_{TT} b_T^2,\\
 b_2&=u_{xx}=-[D(f_b,\Lambda,z)]^{-1}
              (H_1,H_2,H_3,0)^T,\qquad
 k_0=N\pi b_2.
 \end{aligned}
\end{equation}
Writing the projected fold as $C=C_f(p)$, we take
$y=-(C-C_f(p))/k_0$. At the zero its gradient is $n=-N/k_0$.
Since $\pi b=0$, the second derivative along the surface is
$y_{xx}=n\pi b_2=-1$. With $\mu=\nu-\nu_0$, the columns of
\eqref{eq:drifts} are
\begin{equation}\label{eq:ph-test}
 \begin{pmatrix}-a&e&\gamma&p_{\mu}\\0&\beta&\eta&q_{\mu}\end{pmatrix}
 =
 \begin{pmatrix}n\\\zeta\end{pmatrix}
 \left( I_x,\ D\mathcal I\,t,\
       \frac{D\mathcal I\,b_2+(H_4,H_5)^T}{2},\ \mathcal I_\nu\right).
\end{equation}
We write $p_\mu,q_\mu$ for the parameter coefficients to distinguish
them from the concentration $p$. Terms from differentiating the
slow coordinate matrix vanish because $\mathcal I=0$ and $\pi b=0$.

\bhead{Step 3. Shift and signs}
Holding $\nu$ fixed on the periodic branch gives
\begin{equation}\label{eq:ph-det}
 u_\eps=-[D(f_b,\mathcal I)]^{-1}\partial_\eps(f_b,\mathcal I),\qquad
 S_\eps=\partial_\eps\Lambda+D\Lambda\,u_\eps .
\end{equation}
The unknowns include $T$, so this derivative includes the endpoint
terms. The verified intervals in Table~\ref{tab:ph} give $a>0$,
$e\ne0$, $\beta<0$, $\rho>0$ and $L<0$. We evaluate
$\nu_1=(\beta-S_\eps)/\rho$ in \eqref{eq:shift} before rounding.
The resulting enclosures lie strictly inside the last row of
Table~\ref{tab:ph}, giving \eqref{eq:ph-shift}. The asserted
bifurcation and stability now follow from Theorem~\ref{thm:main}.
\end{proof}

\appendix
\section{The cubic after cancellation in the oscillator}\label{sec:feedback-proof}

We take the critical parameter from the first line of
\eqref{eq:feedback} and derive the cubic in the second. A periodic
change of coordinates reduces the calculation to one for an
autonomous vector field. We need only one unknown mean of the
critical orbit, which we determine from the condition that the
critical pair be purely imaginary in the vector field.

\subsection{Averaging the spatial Taylor polynomial}
In \eqref{eq:phase} replace $-2y$ by $-3y$ and $y-r^2$ by
$y-r^2+\eps b r^3$ as in Section~\ref{sec:feedback}.
Here $C=\cos(2\pi\phi)$, $S_1=\sin(2\pi\phi)$ and $h=1/(2\pi)$.
Write $\delta=\sqrt\eps$, $k=h/2+h^2/4$, $m_0=3/2+k$ and let
$(r_*,y_*,z_*)$ be the critical periodic solution. By
\eqref{eq:harmonics} and the first line of \eqref{eq:feedback},
\begin{align*}
 r_*&=\delta^2(-3/2-h^2 C)+\delta^4 R_2(\phi)+O(\delta^6),\\
 y_*&=\delta^2 h S_1+O(\delta^4),\qquad
 z_*=\delta^2(-m_0-h C)+O(\delta^4).
\end{align*}
We centre the coordinates on this orbit by writing
$(r-r_*,y-y_*,z-z_*)=(\delta u,\delta^2 v,\delta^2 w)$.
The equation for $\xi=(u,v,w)$ has no constant term. We retain its
Taylor polynomial through spatial degree three and expand that
polynomial as $\sum_{j=1}^4\delta^j F_j(\phi,\xi)+O(\delta^5)$.

To compute the $F_j$ from \eqref{eq:phase} with the modifications
of Section~\ref{sec:feedback}, it suffices to expand the square root
through $r^3$ and the inverse denominator through $(r+z)^4$.
Indeed, each term of spatial degree at most three in $r^4$ contains
at least one factor $r_*=O(\delta^2)$. In the radial equation the
$r$ derivative of $(1+r)/(1+r+z)=1-z/(1+r+z)$ is $O(\delta^2)$.
Thus among the terms of order $\delta^4$ and higher in the critical
solution or parameter, only $R_2$ contributes at the retained orders.
Its contribution is $-2R_2(\phi)u$ in the first component of $F_4$.

We continue to omit spatial degrees above three. For a periodic
substitution $\xi=\zeta+\sum_{j=1}^4\delta^j H_j(\phi,\zeta)$, write
$H_{<j}=\sum_{l<j}\delta^l H_l$. Comparing the two expressions for
$\xi'$ order by order, we obtain the autonomous coefficients $A_j$
and the periodic corrections $H_j$ from
\begin{equation}\label{eq:periodicavg}
 \begin{aligned}
 K_j&=[\delta^j]\left(
    \sum_{l=1}^j\delta^l F_l(\phi,\zeta+H_{<j})
      -D_\zeta H_{<j}\sum_{l=1}^{j-1}\delta^l A_l(\zeta)\right),\\
 A_j&=\av{K_j},\qquad
 \partial_\phi H_j=K_j-A_j,\qquad \av{H_j}=0 .
 \end{aligned}
\end{equation}
Here the mean is over one turn. To form the primitive we multiply
each nonconstant harmonic $e^{2\pi\ii n\phi}$ by $h/(\ii n)$.
In particular $A_4$ depends on $R_2$ only through $U_2=\av{R_2}$.

Writing $\zeta=(u,v,w)$ in the following polynomials, we obtain
\begin{align*}
 A_1&=(v-u^2,-u,0)^T,\qquad
 A_2=(3u,u^2-3v+w,v-w)^T,\\
 A_3&=\begin{pmatrix}
  (m_0-w)(v-u^2)\\
  -(3+2k)u-u^3+3uv\\
  -h^3u/2-u(v-w)
 \end{pmatrix},\\
 A_{4,1}&=(9/2+3k+h^3+h^4/2-2U_2)u
  +(m_0+b)u^3-m_0uv+uvw-3uw,\\
 A_{4,2}&=(6+4k-h^4/2)u^2-(9+3k+h^4/2)v+(3-h/2-3h^2/4)w\\
 &\qquad -3u^2v-u^2w+3vw-w^2,\\
 A_{4,3}&=h^3(3u^2+v)/4+(3+k+u^2-w)(v-w).
\end{align*}
Through degree three in $\zeta$, the exact transformed return
agrees with the time-one map of an autonomous field $\delta A$,
where
\begin{equation}\label{eq:vectorjet}
 A=A_1+\delta A_2+\delta^2 A_3+\delta^3 A_4+O(\delta^4).
\end{equation}
For this assertion we work on the finite-dimensional space of cubic
Taylor polynomials of fields fixing zero. The map taking a field
to its time-one displacement through degree three has derivative
equal to the identity at the zero field. Since the return equals
the identity at $\delta=0$, the inverse function theorem gives a
unique small field, smoothly divisible by $\delta$. Integrating
the jets in \eqref{eq:periodicavg} over one period yields
\eqref{eq:vectorjet}. We need no embedding of the full return
in a flow.

\subsection{The real part in Hopf coordinates}
We determine $U_2$ from the linear part of $A$ before computing
the real cubic and converting it to the original amplitude.

\bhead{Step 1. Determining the unknown mean}
We impose the crossing condition on $J=DA(0)$ using the time-one
representation. Its eigenvalues are a purely imaginary pair
$\pm\ii\Omega$ and a real eigenvalue. The latter equals $\tr J$,
so with $\sigma_2=((\tr J)^2-\tr(J^2))/2$ we have
\[
 0=\det J-(\tr J)\sigma_2
   =\delta^3(-3h^3/2+2U_2+1/2)+O(\delta^4).
\]
It follows that $U_2=3h^3/4-1/4$, and
$\Omega^2=\sigma_2=1+\delta^2(3k-11/2)+O(\delta^4)$.

\bhead{Step 2. The constant and second harmonics}
Let $q$ be a right vector of $J$ for $\ii\Omega$ with first entry
one, and $p$ a left row for the same eigenvalue with $pq=1$.
Writing $B=D^2A(0)$ and $C_3=D^3 A(0)$, we set
\[
 t_0=J^{-1} B(q,\bar q),\qquad
 t_2=(2\ii\Omega\Id-J)^{-1}B(q,q).
\]
Matching the constant and second harmonics gives the quadratic
terms $-t_0|w_c|^2+\Rea(t_2 w_c^2)$ in the change from complex
amplitude $w_c$ to $\zeta$. We then project the $w_c^2\bar w_c$
equation by $p$ to obtain the cubic of $A$,
\begin{equation}\label{eq:flowcubic}
 c=\tfrac12 p\left[C_3(q,q,\bar q)-2B(q,t_0)+B(\bar q,t_2)\right].
\end{equation}

Only the system for $t_0$ requires special care. We divide its
third equation by $\delta$. The limiting row is $(0,1,-1)$ and
the resulting matrix is invertible at zero. After division the
unknown fourth-order terms of $A$ can enter the third row at order
three. At that order they affect only the last component of $t_0$,
since the first two rows at $\delta=0$ are $(0,1,0)$ and $(-1,0,0)$.
But $D^2A_1$ uses only the first component, so this uncertainty
does not enter \eqref{eq:flowcubic} through order three. All other
systems are regular without division.

\bhead{Step 3. Coefficient recursion}
We compute $q,p^T$ from rows two and three of $\ii\Omega\Id-J$
and its transpose, respectively. The remaining equations are
$q_1=1$ and $pq=1$. We then solve for $t_0,t_2$. In each system
$Mt=d$ we write $M_l=[\delta^l]M$ and use the recursion
\[
 [\delta^j]t=M_0^{-1}\left([\delta^j]d-
    \sum_{l=1}^j M_l[\delta^{j-l}]t\right),\qquad j=0,1,2,3 .
\]
By Step~2 we need only $j\le2$ for the third component of $t_0$.
Writing $t_{k,i}$ for component $i$ of $t_k$, we obtain
$q=(1,\ii,0)^T+O(\delta)$, $p=(1,-\ii,0)/2+O(\delta)$ and the
following intermediate values.
\begin{align*}
 t_{0,1}&=2\delta+(2h^4-3h^3-2h+16)\delta^3+O(\delta^4),\\
 t_{0,2}&=-2-6\delta^2+O(\delta^4),\qquad
 t_{0,3}=-2-(3h^3+14)\delta^2+O(\delta^3),\\
 t_{2,1}&=4\ii/3+4\delta/3+\ii(4-2k/3)\delta^2\\
 &\qquad +(2h^4/3-h^3/3-14k/3+23/2)\delta^3+O(\delta^4).
\end{align*}
Using all the indicated orders of $q,p,t_0,t_2$ in
\eqref{eq:flowcubic} gives
\[
 c=-2\ii/3-\ii(k/3+28/3)\delta^2
    +(h^4-5h^3/2+6k-2h-3+3b/2)\delta^3+O(\delta^4).
\]
\bhead{Step 4. Returning to the original amplitude}
The real cubic for the return in this amplitude is $\delta\Rea c$.
To recover the normalization in the original section we transport
the eigenvector back to the coordinate $x$ of \eqref{eq:model-data}.
Its first component is $\delta(-2+O(\delta))$ since the periodic
substitution is tangent to the identity at $\delta=0$ and
$x_r(0)=-2$. Dividing by the squared modulus of this component
gives the second line of \eqref{eq:feedback} with error $O(\delta^3)$.
Since $\ell$ is smooth and even in signed $\delta$, the error is
$O(\delta^4)$.

\section{Interval verification of the calcium example}\label{sec:verify}

Only the application in Proposition~\ref{prop:ph} uses
computer-assisted estimates. For each of the two specified systems
we enclose a zero of \eqref{eq:shoot}, verify minimality of the
period and bound the derivatives in \eqref{eq:ph-test} and
\eqref{eq:ph-det}.

\subsection{Boxes and inequalities}
Write $w=(r_0,C,p,T,\nu)$ in this appendix. Let $\mathcal B$ be the
closed cube $\|w-w_0\|_\infty\le 10^{-27}$. The two centres $w_0$
have the following exact decimal coordinates.
\[
\begin{array}{rl}
\multicolumn{2}{c}{K=0.4}\\
 r_0&0.789596289430824284951299206539426569265821444\\
 C&0.679697312365731869413959526265041821766248167\\
 p&0.515049963922166337598626173887268807342070775\\
 T&22.568925584312732493482988509149374879923942300\\
 \nu&0.092639363831160419140734523029418098075279974
\end{array}
\]
\[
\begin{array}{rl}
\multicolumn{2}{c}{K=0.05}\\
 r_0&0.711940576988976213776791230451402173493194382\\
 C&2.321349086927259507139072669437510843825500730\\
 p&0.147390767436658352262637745663961584081351647\\
 T&19.146409828208781516443038663610840910731681679\\
 \nu&0.129010682076415623811774884964429045690717136
\end{array}
\]
Let $Q(w)=\mathcal Q(u,\nu,0)$. We enclose $D_wQ$ on the cube
in a ball matrix $D_{\mathcal B}$. We invert the midpoint matrix
of $D_{\mathcal B}$ in ball arithmetic and take $R$ to be the
midpoint of the resulting enclosure. In both cases we obtain
\begin{equation}\label{eq:ph-kraw}
 \|R Q(w_0)\|_\infty<10^{-34},\qquad
 \|\Id-R D_{\mathcal B}\|_\infty<10^{-12}.
\end{equation}
The matrix norm is the maximum absolute row sum. The second bound
implies that $R$ is invertible and that $w\mapsto w-RQ(w)$ is a
contraction. Together with the first bound it shows that the image
of the cube lies in its interior. Thus $Q$ has a unique zero there.

For the three four-dimensional systems in \eqref{eq:ph-coords},
\eqref{eq:ph-second} and \eqref{eq:ph-det}, we verify that the
interval determinants exclude zero and enclose the solutions.
We compute all rows of Table~\ref{tab:ph} from the full enclosures
before rounding. For each printed interval $[l,u]$ and computed
ball $\mathcal J_0$, we check $l<\inf\mathcal J_0$ and
$\sup\mathcal J_0<u$. In the last row we apply this test to the
ball for the quotient $(\beta-S_\eps)/\rho$ itself.

\begin{table}
\caption{Enclosures on the two isolated layer cycles.}\label{tab:ph}
\centering
\begin{tabular}{c|rr}
 & $K=0.4$ & $K=0.05$\\ \hline
 $N I_x$ & $[-4.302,-4.301]$ & $[-31.268,-31.267]$\\
 $k_0$ & $[-0.000603,-0.000602]$ & $[-0.01089,-0.01088]$\\
 $a$ & $[7139.69,7139.70]$ & $[2872.47,2872.48]$\\
 $e$ & $[-72662,-72661]$ & $[-689447,-689446]$\\
 $\beta$ & $[-16.542,-16.541]$ & $[-9.647,-9.646]$\\
 $\gamma$ & $[-1248.87,-1248.86]$ & $[118.67,118.68]$\\
 $\eta$ & $[-0.01216,-0.01215]$ & $[0.00515,0.00516]$\\
 $\rho$ & $[121.30,121.31]$ & $[212.66,212.67]$\\
 $L$ & $[-0.079983,-0.079982]$ & $[-0.107628,-0.107627]$\\
 $S_\eps$ & $[-1527.01,-1527.00]$ & $[-1353.28,-1353.27]$\\
 $\nu_1$ & $[12.45196,12.45197]$ & $[6.31802,6.31803]$
\end{tabular}
\end{table}

\subsection{A Taylor step with derivative bounds}
A step of length $h$ has five outputs, the final $c,r$ and the
increments of $\Lambda$ and $\mathcal I$ in \eqref{eq:shoot}.
The inputs are the current $c,r,C,p$, with $\nu,\eps$ as parameters.
We expand in $s$ with $t=t_{\rm in}+hs$. In the main run we take
$m=53$ and $R_t=7$, retaining powers through $s^m$ and bounding
the holomorphic step on $|s|\le R_t$.

To bound the remainders for values and derivatives together, we
also allow complex perturbations of $c,r,C,p$ and $\eps$. Each
increment has modulus at most $d=10^{-7}$ about any real input
under consideration at $\eps=0$.

For the four states in \eqref{eq:ph} take radii
\[
 w_c=(c+0.05)/9,\qquad w_r=1/50,\qquad w_C=w_p=10^{-4}
\]
about the current input enclosure. Here $w_c$ is evaluated on the
input interval. We enclose each complex disc in a rectangle with
these half-widths in both components, using the upper end of the
radius. Let $M_i$ bound the modulus of each right-hand side of
\eqref{eq:ph} on these rectangles with $|\eps|\le d$. We verify that
the rational expressions have finite interval bounds there and that
\begin{equation}\label{eq:picard}
 d+R_t h M_i < w_i\qquad(i=c,r,C,p)
\end{equation}
using the lower endpoints on the right. By \eqref{eq:picard}
the Picard iterates remain in the rectangles, where the field has
a finite Lipschitz bound. Along radial segments the exponential
series bounds the successive differences. The iterates therefore
converge uniformly, and the limit is jointly holomorphic in time
and the perturbed inputs.

For each fast output let $P$ be the modulus bound on its rectangle.
For a quadrature let $P$ be $R_t h$ times the modulus bound of its
integrand there. By Cauchy's estimate in $s$, the error at $s=1$
is at most
\begin{equation}\label{eq:tails}
 E=P/((R_t-1)R_t^m).
\end{equation}
We next apply Cauchy's estimates in the perturbed inputs to the
tail itself. Uniformly over the real input box, the bound is $E/d$
for each first partial and $2E\|v\|_1^2/d^2$ for the second
derivative in direction $v$.

Each step has length $h=Tj/2^{26}$ for a positive integer $j$.
We propose the integer part of
$0.99\cdot 2^{26}\min_i (w_i-d)/(T R_t M_i)$, capped by the
number of remaining units. The proof is independent of rounding
in this proposal. We verify \eqref{eq:picard} for the chosen integer
and check that the steps sum to exactly $2^{26}$ units.

During each real step the distances of $c,r$ from their input
values are at most $hM_c,hM_r$, respectively. We check $c>0$ and
$0<r<1$. Whenever the $c$ interval meets $0.2$, we record the
strict sign of $F(0.2,r,C,p)$ throughout the $r$ interval and the
slow box. After consecutive equal signs are combined, both cases
give $+,-,+$, with $F>0.35$ at the endpoint.

All crossings are transverse. An additional upward crossing between
those at $0$ and $T$ would require the sequence $+,-,+,-,+$.
Thus $T$ is a first return and a minimal period.

\subsection{Taylor coefficients and propagation}
We describe the derivative recurrences at $\eps=0$. Write
$X=(c,r)$, $Y=(C,p)$, $f=(F,J)$ and $G=(A,B)$. In the order of
the five outputs, let $q=(f,F_c+J_r,G)$. On truncated series we
write $\mathcal J$ for $h\int_0^s$. We compute the fast solution
and its fundamental matrix $S_f$ successively in degree from
\[
 X=X_{\rm in}+\mathcal J f,\qquad
 S_f=\Id+\mathcal J(f_X S_f).
\]
For example, degree $j$ on the left uses degree $j-1$ of the
integrand times $h/j$. The three quadratures start at zero in each
step. Put $Y_1=\mathcal J G$ for the local slow integrals.

For a variation with initial fast vector $v$ and extra force $b$
in the five rows, the fast variation and the three quadrature
variations are
\[
 H=S_f\left(v+\mathcal J(S_f^{-1} b_{1:2})\right),\qquad
 \mathcal J\left((q_X H+b)_{3:5}\right).
\]
Since $S_f(0)=\Id$, its inverse exists as a series. Subscripts
select consecutive rows. For the two columns corresponding to
$X_{\rm in}$ we use the two unit vectors and $b=0$. For the slow
input, the parameter $\eps$ and the second derivative in a fast
input direction $v_0$, we take $v=0$ and the respective forces
\begin{align*}
 b^{Y_{\rm in}}&= q_Y \quad\text{column by column},\\
 b^\eps&=q_Y Y_1+(A,0,A_c+B_p,0,0)^T,\\
 b^{v_0v_0}&=q_{XX}[S_f v_0,S_f v_0].
\end{align*}
Thus the $\eps$ derivative accounts for the slow motion during the
step and for the divergence of the full system. At $s=1$ the
tail bounds in each row are $E$ from \eqref{eq:tails} for the value,
$E/d$ for each first partial and $2E\|v_0\|_1^2/d^2$ for the second
directional derivative.

To propagate the derivatives, write $L_X,L_Y,L_\eps,L_{XX}$ for
the derivatives of one step and $P_0=\diag(0,0,1,1,1)$ for projection
onto the quadratures. For $i=r_0,C,p,r_0r_0,\eps$ let $D_i$ denote
the cumulative derivative of the five outputs, with fast part $D_i^X$.
The chain rule gives
\[
 D_i^{\rm new}=P_0D_i+L_XD_i^X+
 \begin{cases}
 0 & i=r_0,\\
 (L_Y)_{\cdot 1},\ (L_Y)_{\cdot 2} & i=C,\ p\text{ respectively},\\
 L_{XX}[D_{r_0}^X,D_{r_0}^X] & i=r_0r_0,\\
 L_\eps+L_Y\mathcal I_{\rm in} & i=\eps ,
 \end{cases}
\]
where $\mathcal I_{\rm in}$ is the accumulated slow integral at the
start of the step. Initially only $D_{r_0}=e_2$ is nonzero.
Differentiation at the endpoint gives
\begin{align*}
 \mathcal Q_T&=q(T),&
 \mathcal Q_{r_0T}&=q_X(T)D_{r_0}^X,\\
 \mathcal Q_{TT}&=q_X(T)f(T),&
 \mathcal Q_\nu&=T(0,0,0,4.5d_0,d_1)^T .
\end{align*}
The $r_0$ column of $D_wQ$ is $D_{r_0}-e_2$.

We propagate one value enclosure at $w_0$ and another on
$\mathcal B$. At each step we compute a reference value using the
midpoint of the point enclosure for $X_{\rm in}$ and the centre
values of $C,p,T,\nu$. Let $\Delta$ denote deviations from these
inputs, with $\Delta h$ induced by the deviation in $T$.
For the point enclosure $L_X\Delta X$ bounds the correction to the
five outputs. For the cube we add to the reference outputs the
interval vector
\[
 L_X\Delta X+L_Y\Delta Y
 +h(0,0,0,4.5d_0,d_1)^T\Delta\nu
 +\prod_{i=1}^5[-M_i^q|\Delta h|,M_i^q|\Delta h|],
\]
where $M_i^q$ bounds $|q_i|$ over the step and $|\Delta h|$ is
the maximum step-length deviation. To limit the growth of interval
widths we use signed derivative bounds on the whole input box in
the mean value estimates. In both updates we add the accumulated
quadratures to the last three entries. After each step we include
the point enclosure in the box enclosure.

\subsection{Reproduction}
The accompanying files \texttt{ph\_field.py}, \texttt{ph\_taylor.py}
and \texttt{ph\_verify.py} implement the field, Taylor steps and
bounds, respectively. The computation uses real and complex ball
arithmetic with outward error bounds \cite{Arb,FLINT}, via
\texttt{python-flint} 0.9.0 with FLINT 3.6.0. The 208-bit calculation
gives 4199 and 2863 steps for $K=0.4$ and $0.05$, respectively. A
second run at 248 bits uses $m=57$, $R_t=8$ and the same two cubes,
with 4799 and 3272 steps.
Both runs test \eqref{eq:ph-kraw}, the return conditions, regularity
of the linear systems and strict inclusion in every interval of
Table~\ref{tab:ph}.

\section*{Declaration of AI use}
OpenAI GPT-6.3 Astra, accessed through Codex, was used to assist in
developing mathematical arguments, checking symbolic calculations,
drafting and revising the manuscript, and reviewing the proofs and
reproducibility materials. The author takes responsibility for the
mathematical conclusions and the final content of the manuscript.

\end{document}